\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[margin=28mm,headheight=14pt]{geometry}
\usepackage{booktabs,tikz}
\usetikzlibrary{arrows}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Counterexamples to quaternionic analogues of the Milin and Robertson conjectures},
  pdfauthor={Ren Hu and Pan Lian}}
\definecolor{deepblue}{RGB}{26,74,124}
\definecolor{warm}{RGB}{172,70,26}
\definecolor{sea}{RGB}{14,107,100}
\definecolor{guide}{RGB}{200,211,218}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\HH}{\mathbb H}
\newcommand{\HC}{\mathbb H_{\mathbb C}}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\BB}{\mathbb B}
\newcommand{\DD}{\mathbb D}
\newcommand{\Scal}{\mathcal S_{\HH}}
\newcommand{\iu}{\iota}
\newcommand{\bi}{\mathbf i}
\newcommand{\bj}{\mathbf j}
\newcommand{\bk}{\mathbf k}
\newcommand{\MilinSum}{\mathcal M}
\newcommand{\ScalarSum}{\mathcal M^{\mathrm{sc}}}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\Scpart}{Sc}
\DeclareMathOperator{\Vecpart}{Vec}
\DeclareMathOperator{\Realpart}{Re}
\DeclareMathOperator{\Imagpart}{Im}
\DeclareMathOperator{\Span}{span}
\title[Quaternionic Milin and Robertson conjectures]
{Counterexamples to quaternionic analogues of the
 Milin and Robertson conjectures}
\author[R. Hu]{Ren Hu}
\address{School of Computing and Information Technology\\
Great Bay University\\
University Road No. 16, Dongguan 523000, Guangdong, China}
\address{Tsinghua Shenzhen International Graduate School\\
Tsinghua University\\
Xili University Town, Nanshan District\\
Shenzhen 518055, Guangdong, China}
\email{renhu@gbu.edu.cn}

\author[P. Lian]{Pan Lian}
\address{School of Mathematical Sciences\\
Tianjin Normal University\\
Binshui Road No. 393, Tianjin 300387, China}
\email{panlian@tjnu.edu.cn}
\date{}
\makeatletter
\@ifundefined{subjclassname@2020}{%
  \@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}%
}{}
\makeatother

\begin{document}
\begin{abstract}
We give counterexamples to quaternionic analogues of the Milin and Robertson conjectures for normalized injective slice regular functions on the unit ball. The logarithmic and square-root coefficients are defined using the regular product. Explicit products of two geometric series violate the Milin and Robertson inequalities at orders four and seven, respectively, arbitrarily close to the corresponding Koebe rotations. A different family violates the Robertson inequality at all sufficiently large orders. For a bounded injective function, the Robertson sum divided by its order is unbounded.

Even the Milin inequality for the scalar parts of the logarithmic coefficients fails. For every $0<d<1$ we construct a function for which the scalar Milin sum divided by its order tends to infinity, although $\sup_{j\ge2}|a_j|/j<1$ and $\lim_{r\uparrow1}(1-r)^2\max_{|q|=r}|f(q)|=d$. All theorems and propositions in the paper have been formally verified in Lean 4 without additional mathematical axioms.

\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $f(z)=z+\sum_{j\ge2}a_jz^j$ be holomorphic and univalent in the unit disk $\DD$, and write
\[
 \log\frac{f(z)}z=2\sum_{k\ge1}\gamma_k z^k,\qquad
 \left(\frac{f(z)}z\right)^{1/2}=\sum_{k\ge0}p_kz^k,\qquad p_0=1.
\]
Milin \cite{Milin} and Robertson \cite{Robertson} conjectured, respectively, that for every $n\ge2$
\begin{align}
 \MilinSum_n(f)&=\sum_{k=1}^{n-1}(n-k)
        \left(k|\gamma_k|^2-\frac1k\right)\le0,
       \tag{M}\label{eq:M}\\
 S_n(f)&=\sum_{k=0}^{n-1}|p_k|^2\le n.
       \tag{R}\label{eq:R}
\end{align}
Robertson stated \eqref{eq:R} for the odd function $\sqrt{f(z^2)}$, in which $p_k$ is the coefficient of $z^{2k+1}$. Inequality \eqref{eq:M} implies \eqref{eq:R}, which in turn implies the Bieberbach bound $|a_n|\le n$. De Branges \cite{deBranges} proved \eqref{eq:M}, and hence all three statements.

In the quaternionic setting, univalent functions are replaced by the class $\Scal$ of injective slice regular functions $f(q)=q+\sum_{j\ge2}q^ja_j$ on the unit ball $\BB$ of the quaternions $\HH$. The bound $|a_n|\le n$ is known for several subclasses \cite{GalGCS,XuRen,GoriVlacci}, and Xu and Ren \cite{XuRen} posed it as an open problem for the whole class. If the logarithm and the square root are taken with respect to the regular product, then \eqref{eq:M} and \eqref{eq:R} make sense on $\Scal$, and the two implications above remain true. It is therefore natural to ask whether these inequalities hold for every $f\in\Scal$.

We show that neither does. Explicit products of two geometric series violate \eqref{eq:M} at order four and \eqref{eq:R} at order seven, and a further family violates \eqref{eq:R} at all large orders (Theorem~\ref{th:ordered}). For a bounded function in $\Scal$, the quotient $S_n(f)/n$ can be unbounded (Theorem~\ref{th:bounded}). Even the weaker form of \eqref{eq:M} that involves only the scalar parts of the $\gamma_k$ fails (Theorem~\ref{th:scalar}).

The rest of this paper is organized as follows. Section~\ref{sec:pre} collects the facts we need about slice regular functions and their logarithmic coefficients. Section~\ref{sec:counter} contains the counterexamples. The construction needed for Theorem~\ref{th:scalar} is carried out in Section~\ref{sec:construction}. Appendix~\ref{app:odd} shows that the odd square-root transform need not preserve injectivity.

\section{Preliminaries}\label{sec:pre}

\subsection{Stems and spheres} We use the stem representation of slice regular functions \cite{GP,GSS}. Let $\BB$ be the open unit ball in $\HH$. In $\HC=\HH\otimes_{\RR}\CC$ the complex unit $\iu$ commutes with every quaternion. A holomorphic stem $F$ satisfies $F(\bar z)=\overline{F(z)}$, where the bar conjugates only the complex variable and the complex components. Write $F(x+\iu y)=\alpha+\iu\beta$ with $\alpha,\beta\in\HH$. The induced slice regular function is given by
\begin{equation}\label{eq:stem}
 f(x+Iy)=\alpha+I\beta,\qquad I\in\HH,\quad I^2=-1 .
\end{equation}
For power series and Laurent series with quaternionic coefficients, \eqref{eq:stem} follows term by term. For $z=x+\iu y$ set
\[
 [z]=\{x+Jy:J\in\HH,\ J^2=-1\}.
\]
If $y\ne0$, this is a two-sphere of radius $|y|$ centered at $x$, and the complex slice $\CC_I=\RR+I\RR$ meets it in the two points $x\pm Iy$. If $y=0$, it is the point $x$. Clearly $[z]=[\bar z]$. When the variable makes the meaning clear, we use the same letter for a stem and the function it induces.

The regular product $f*g$ is induced by the product of the stems. For example, the coefficient of $q^m$ in $f*g$ is $\sum_{j=0}^m a_j b_{m-j}$ if the coefficient sequences are $(a_j)$ and $(b_j)$. A scalar stem with real coefficients preserves each complex slice. By \eqref{eq:stem}, multiplication by such a stem on the left and composition with it on the inside agree with the corresponding pointwise operations.

Let $X\mapsto X^c$ extend quaternionic conjugation complex linearly. We write $\Scpart X=(X+X^c)/2$, $\Vecpart X=X-\Scpart X$ and use the complex bilinear extension of the Euclidean dot product. Then
\begin{align}
 N(X)&=XX^c=X\cdot X,\qquad N(XY)=N(X)N(Y),\notag\\
 X^2&=2(\Scpart X)X-N(X),\qquad X^{-1}=X^c/N(X)\quad(N(X)\ne0).
 \label{eq:quad}
\end{align}
In particular, $N(\alpha+\iu\beta)=|\alpha|^2-|\beta|^2+ 2\iu\,\alpha\cdot\beta$. When estimating complexified quaternions we use the Euclidean length $\|\alpha+\iu\beta\|=(|\alpha|^2+|\beta|^2)^{1/2}$. Unlike $\|X\|^2$, the quadratic polynomial $N(X)$ can vanish for $X\ne0$. Its zeros tell us which values $f$ takes on a given sphere.

\begin{lemma}\label{lem:spheres}
A value $p\in\HH$ occurs on $[z]$ precisely when $N(F(z)-p)=0$. On a nonreal sphere the restriction of $f$ is either constant or injective.
\end{lemma}
\begin{proof}
By the formula for $N$, the equation $N(F(z)-p)=0$ is equivalent to
\[
 |\alpha-p|=|\beta|,\qquad (\alpha-p)\cdot\beta=0.
\]
If $\beta=0$, the function is constant on $[z]$ with value $\alpha$. Otherwise, the two conditions mean that $(p-\alpha)\beta^{-1}$ has modulus one and zero scalar part. It is then the unique imaginary unit $I$ for which $\alpha+I\beta=p$.
\end{proof}

\begin{lemma}\label{lem:inverse}
Let $M(z)=z^{-1}+O(1)$ be a holomorphic stem on $\DD\setminus\{0\}$ whose induced map $m$ omits zero. Then $F=M^{-1}$ extends across zero with $F(z)=z+O(z^2)$. Its induced map is injective on $\BB$ if and only if $m$ is injective on $\BB\setminus\{0\}$.
\end{lemma}
\begin{proof}
Since $m$ omits zero, Lemma~\ref{lem:spheres} gives $N(M)\ne0$. Near zero we have $F=z(zM)^{-1}=z+O(z^2)$. On the punctured disk $N(F)=1/N(M)$, so the induced function $f$ vanishes only at zero. For $p\in\HH\setminus\{0\}$ we have
\[
 F-p=M^{-1}(p^{-1}-M)p,\qquad
 N(F-p)=\frac{|p|^2N(M-p^{-1})}{N(M)} .
\]
By Lemma~\ref{lem:spheres}, $f$ takes $p$ on exactly the spheres on which $m$ takes $p^{-1}$. This accounts for equal values on different spheres. On any one nonreal sphere, $m$ is constant precisely when $M(z)\in\HH$. Since $M(z)\in\HH$ if and only if $M(z)^{-1}\in\HH$, the restrictions of $m$ and $f$ to that sphere are either both constant or both injective.
\end{proof}

\subsection{Regular logarithms and square roots} Let $f\in\Scal$ have stem $F$, and write
\[
 F(z)=\sum_{j\ge1}z^ja_j,\qquad a_1=1,\qquad A(z)=F(z)/z.
\]
Since $A(0)=1$, we may define near zero
\begin{equation}\label{eq:germs}
 \tfrac12\log A(z)=\sum_{k\ge1}z^k\gamma_k,\qquad
 P(z)=\exp\bigl(\tfrac12\log A(z)\bigr)=\sum_{k\ge0}z^kp_k .
\end{equation}
Then $P(0)=1$ and $P^2=A$. We define $\MilinSum_n(f)$ and $S_n(f)$ by the formulas in \eqref{eq:M} and \eqref{eq:R}. They depend only on $a_2,\ldots,a_n$, so the two inequalities are meaningful even if the series in \eqref{eq:germs} converge only near zero. For regular logarithms and roots on larger domains we refer to \cite{AdF,AM,GPV}.

The next lemma contains the two implications stated in the introduction. Its proof uses only the algebra of the series and the multiplicativity of the quaternionic norm.

\begin{lemma}\label{lem:chain}
For every normalized quaternionic series as in \eqref{eq:germs},
\[
 |a_n|\le S_n(f)\le n\exp\bigl(\MilinSum_n(f)/n\bigr).
\]
\end{lemma}
\begin{proof}
Since $P^2=A$, the triangle inequality and Cauchy--Schwarz give
\[
 |a_n|=\left|\sum_{j=0}^{n-1}p_jp_{n-1-j}\right|
 \le\sum_{j=0}^{n-1}|p_j|\,|p_{n-1-j}|
 \le \sum_{j=0}^{n-1}|p_j|^2=S_n(f).
\]

For the second bound we use a real series with nonnegative coefficients. Put
\[
 \sum_{j\ge0}b_j z^j=\exp\left(\sum_{j\ge1}|\gamma_j|z^j\right),
 \qquad T_m=\sum_{j=0}^m b_j^2.
\]
Expand both exponentials in powers of their arguments. Each ordered product of the $\gamma_j$ in $p_m$ has modulus equal to the corresponding product of the $|\gamma_j|$ in $b_m$. Hence $|p_m|\le b_m$ and $S_n(f)\le T_{n-1}$.

Logarithmic differentiation of the real series gives
\[
 m b_m=\sum_{j=1}^m j|\gamma_j|b_{m-j}.
\]
By Cauchy--Schwarz and the identity $T_m-T_{m-1}=b_m^2$,
\[
 m^2(T_m-T_{m-1})\le T_{m-1}\sum_{j=1}^m j^2|\gamma_j|^2 .
\]
Using $\log x\le x-1$ with $x=mT_m/((m+1)T_{m-1})$ now gives
\[
 \log\frac{mT_m}{(m+1)T_{m-1}}
 \le\frac{\sum_{j=1}^m(j^2|\gamma_j|^2-1)}{m(m+1)} .
\]
Sum over $1\le m<n$. Since $T_0=1$, the left side telescopes to $\log(T_{n-1}/n)$. On the right the coefficient of $j^2|\gamma_j|^2-1$ is $\sum_{m=j}^{n-1}1/(m(m+1))=1/j-1/n$. We obtain $\log(T_{n-1}/n)\le\MilinSum_n(f)/n$, as required.
\end{proof}

\subsection{The scalar part of the logarithm}\label{sec:scalarlog} If $f\in\Scal$, then $f$ vanishes only at zero. Lemma~\ref{lem:spheres} and $A(0)=1$ imply that $N(A)$ has no zeros in $\DD$. Its logarithm with value zero at the origin therefore exists throughout $\DD$. Near zero, $\log A$ commutes with $(\log A)^c$ because their sum is the scalar $2\Scpart(\log A)$. Multiplying their exponentials gives $N(A)=\exp(2\Scpart(\log A))$. In particular,
\begin{equation}\label{eq:scalarell}
 \tfrac12\log N(A(z))=2\sum_{k\ge1}(\Scpart\gamma_k)z^k
 \qquad (z\in\DD).
\end{equation}
Thus the scalar part extends to the whole disk even when the series for $\log A$ has a smaller radius of convergence.

\section{Counterexamples}\label{sec:counter}

\subsection{Products of two geometric series}\label{sec:products} For unit quaternions $u,v$, let $f_{u,v}$ be the function with stem
\begin{equation}\label{eq:products}
 F_{u,v}(z)=z(1-zv)^{-1}(1-zu)^{-1},\qquad
 A^{-1}=(1-zu)(1-zv).
\end{equation}

\begin{lemma}\label{lem:products}
For all unit quaternions $u,v$, the function $f_{u,v}$ belongs to $\Scal$ and satisfies $|a_j|\le j$ for every $j\ge1$.
\end{lemma}
\begin{proof}
Direct expansion and inversion give
\begin{equation}\label{eq:inverseproduct}
 a_j=\sum_{\ell=0}^{j-1}v^\ell u^{j-1-\ell},\qquad
 M(z)=F_{u,v}(z)^{-1}=z^{-1}-(u+v)+zuv .
\end{equation}
Each term in $a_j$ has modulus one, so $|a_j|\le j$. The roots of $N(1-zu)=1-2z\Scpart u+z^2$ lie on the unit circle, and the same holds for $v$. Hence $N(M)$ has no zeros in the punctured disk. The induced map $m(q)=q^{-1}-(u+v)+q\,uv$ therefore omits zero. For distinct $p,q\in\BB\setminus\{0\}$,
\[
 |p^{-1}-q^{-1}|=\frac{|p-q|}{|p||q|}>|p-q|=|(p-q)uv|.
\]
Thus $m(p)-m(q)$ cannot vanish. Lemma~\ref{lem:inverse} gives $f_{u,v}\in\Scal$.
\end{proof}

We are mainly interested in the family
\begin{equation}\label{eq:parameters}
 u=\cos\theta+e\sin\theta,\qquad
 v=\cos\theta+e'\sin\theta,\qquad 0<\theta\le\pi/2,
\end{equation}
where $e,e'$ are imaginary units, that is, $e^2=(e')^2=-1$. Let $\varphi$ be the angle between $e$ and $e'$ and put
\begin{equation}\label{eq:kappa}
 \kappa=\frac{1-e\cdot e'}2=\sin^2(\varphi/2).
\end{equation}
The points $u$ and $v$ lie on the two-sphere $[u]=\{\cos\theta+J\sin\theta:J^2=-1\}$, but for $0<\kappa<1$ they lie in different complex slices $\CC_e=\RR+e\RR$ and $\CC_{e'}$ (Figure~\ref{fig:parameters}). When $\kappa=0$ we have $u=v$, and $F_{u,u}(z)=z(1-zu)^{-2}$ is the series of a rotation of the Koebe function. In this case \eqref{eq:M} and \eqref{eq:R} are equalities. We write $\bi,\bj,\bk$ for the standard quaternionic units.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,>=stealth,
    dotu/.style={circle,fill=deepblue,draw=white,line width=.5pt,inner sep=0pt,minimum size=5.4pt},
    dotv/.style={dotu,fill=warm}]
 \begin{scope}[x={(1.350cm,-.416cm)},y={(0cm,2.028cm)},z={(-1.609cm,-.349cm)}]
   \shade[inner color=white,outer color=black!7] (0,0,0) circle[radius=2.1cm];
   \draw[black!45] (0,0,0) circle[radius=2.1cm];
   \draw[sea!70!black,densely dashed] plot[domain=224.9:269.9,samples=31,variable=\t]
      (.643,{.766*cos(\t)},{.766*sin(\t)});
   \fill[deepblue,opacity=.15] plot[domain=0:180,samples=73,variable=\t]
      ({cos(\t)},{.866*sin(\t)},{-.5*sin(\t)}) --cycle;
   \draw[deepblue,semithick] plot[domain=0:180,samples=73,variable=\t]
      ({cos(\t)},{.866*sin(\t)},{-.5*sin(\t)});
   \fill[warm,opacity=.15] plot[domain=0:180,samples=73,variable=\t]
      ({cos(\t)},{.866*sin(\t)},{.5*sin(\t)}) --cycle;
   \draw[warm,semithick] plot[domain=0:180,samples=73,variable=\t]
      ({cos(\t)},{.866*sin(\t)},{.5*sin(\t)});
   \draw[sea!70!black,semithick] plot[domain=-90.1:224.9,samples=121,variable=\t]
      (.643,{.766*cos(\t)},{.766*sin(\t)});
   \draw[black!70] (-1,0,0)--(1,0,0);
   \draw[->,black!70] (1,0,0)--(1.95,0,0) node[right] {$\RR$};
   \draw[deepblue,semithick] (.643,0,0)--(.643,.663,-.383);
   \draw[warm,semithick] (.643,0,0)--(.643,.663,.383);
   \draw plot[domain=-30:30,samples=25,variable=\t]
      (.643,{.30*cos(\t)},{.30*sin(\t)});
   \node at (.643,.42,0) {$\varphi$};
   \fill (0,0,0) circle[radius=1.1pt] node[below=1pt] {$0$};
   \fill (.643,0,0) circle[radius=1.1pt] node[below=1pt] {$\cos\theta$};
   \node[dotu] at (.643,.663,-.383) {};
   \node[deepblue,above right=-1pt] at (.643,.663,-.383) {$u$};
   \node[dotv] at (.643,.663,.383) {};
   \node[warm,left=1pt] at (.643,.663,.383) {$v$};
   \node[deepblue] at (0,1.00,-.60) {$\CC_e$};
   \node[warm] at (-.52,.93,.56) {$\CC_{e'}$};
   \node[sea!70!black] at (.643,-.46,.36) {$[u]$};
 \end{scope}
 \begin{scope}[shift={(5.55,-1.55)},scale=3.3]
   \draw[black!45] (0,0) ++(-6:1) arc[start angle=-6,end angle=75,radius=1];
   \draw[deepblue,semithick] (0,0)--(0:1);
   \draw[warm,semithick] (0,0)--(60:1);
   \draw[black!75] (0:1)--(60:1);
   \draw[black!60,densely dashed] (0,0)--(30:.866);
   \draw[black!60,thin] (30:.806)--++(120:.06)--++(30:.06);
   \draw (0:.20) arc[start angle=0,end angle=60,radius=.20];
   \node at (45:.285) {$\varphi$};
   \node[fill=white,inner sep=1pt] at (30:.56) {$\sqrt{1-\kappa}$};
   \node[anchor=east,inner sep=2pt] at (43:.87) {$\sqrt\kappa$};
   \fill (0,0) circle[radius=.011] node[below left=-1pt] {$0$};
   \node[dotu] at (0:1) {};
   \node[dotv] at (60:1) {};
   \node[deepblue,anchor=west] at (0:1.05) {$e$};
   \node[warm,anchor=west] at (60:1.05) {$e'$};
 \end{scope}
\end{tikzpicture}
\caption{The parameters of $f_{u,v}$. The left panel shows the unit ball in the three-dimensional space spanned by $1,e,e'$, with half of each slice disk. The sphere $[u]$ meets this space in the circle through $u$ and $v$. The right panel shows the plane of $e$ and $e'$. Half of the chord between them has length $\sqrt\kappa=\sin(\varphi/2)$. When $\varphi=0$ the function is a rotation of the Koebe function.} \label{fig:parameters}
\end{figure}

\begin{theorem}\label{th:ordered}
Let $u,v$ be as in \eqref{eq:parameters}, with $\kappa$ given by \eqref{eq:kappa}. \makeatletter\@beginparpenalty=10000\makeatother
\begin{enumerate}
\renewcommand{\theenumi}{\roman{enumi}}
\item\label{it:milin} If $\theta=\pi/2$ and $0<\kappa\le1/2$, then
\begin{gather*}
 \MilinSum_4(f_{u,v})=\kappa\left(2-4\kappa-\tfrac43\kappa^2\right),
 \qquad
 \MilinSum_n(f_{u,v})>0\quad(n\ge5),\\
 \frac{\MilinSum_n(f_{u,v})}{n}=\frac{\kappa}{1-\kappa}\log n+O(1).
\end{gather*}
In particular, $\MilinSum_4(f_{u,v})=11/48$ for $u=\bi$ and $v=(\bi+\sqrt3\,\bj)/2$.
\item\label{it:seven} If $\theta=\pi/4$ and $0<\kappa\le1/24$, then $S_7(f_{u,v})>7$.
\item\label{it:large} For each $0<\theta<\pi/4$ there exist $\kappa_0>0$ and $n_0$ such that $S_n(f_{u,v})>n$ whenever $0<\kappa\le\kappa_0$ and $n\ge n_0$.
\end{enumerate}
In \eqref{it:seven} and \eqref{it:large} the square root $P$ is holomorphic throughout $\DD$.
\end{theorem}

As $e'\to e$, each coefficient in \eqref{eq:inverseproduct} tends to the corresponding coefficient of $z(1-zu)^{-2}$. Since $|a_j|\le j$, the functions $f_{u,v}$ converge locally uniformly on $\BB$ to a rotation of the Koebe function. Thus the violations at orders four and seven occur arbitrarily close to cases of equality, and in part~\eqref{it:large} the same $n_0$ serves for all small $\kappa$.

\subsection{The Milin inequality}\label{sec:milin}

We prove part~\eqref{it:milin} of Theorem~\ref{th:ordered}. Here $\theta=\pi/2$, so $u=e$ and $v=e'$ are imaginary units and $u\cdot v=1-2\kappa$. We assume $0<\kappa\le1/2$, identify the imaginary quaternions with $\RR^3$ and set
\[
 \alpha=1-\kappa,\qquad U=u+v,\qquad K=u\times v .
\]
The vectors $U$ and $K$ are orthogonal, with $|U|^2=4\alpha$ and $|K|^2=4\alpha\kappa$.

\subsubsection*{Computing the logarithm} Put $t=z^2$. The inverse of $A=F_{u,v}/z$ is
\[
 B=(1-zu)(1-zv)=1-(1-2\kappa)t+V,\qquad V=-zU+tK .
\]
We have $N(B)=(1+t)^2$ and $V^2=-4\alpha t(1+\kappa t)$. For small real $z>0$ we can write $B/(1+t)=\cos\vartheta+(V/|V|)\sin\vartheta$, where $0<\vartheta<\pi$. Taking scalar parts gives
\[
 \cos\vartheta=\frac{1-(1-2\kappa)t}{1+t},\qquad
 \sin(\vartheta/2)=\sqrt{\frac{\alpha t}{1+t}} .
\]
Now $\log B=\log(1+t)+\vartheta V/|V|$ and $\log A=-\log B$. Hence
\begin{equation}\label{eq:log}
 \log A=-\log(1+t)+(zU-tK)h(t),\qquad
 h(t)=\frac{\arcsin\sqrt{\alpha t/(1+t)}}
                {\sqrt{\alpha t(1+\kappa t)}} .
\end{equation}
The power series for $\arcsin$ shows that the square roots of $t$ cancel in the quotient and that $h$ is analytic at zero with $h(0)=1$. Thus \eqref{eq:log} holds for complex $z$ near zero as well.

Differentiating $h$ gives
\[
 2t(1+\kappa t)h'(t)+(1+2\kappa t)h(t)=\frac1{1+t}.
\]
Write $h(t)=\sum_{m\ge0}(-1)^m \tau_m t^m/(2m+1)$. Comparing coefficients yields
\begin{equation}\label{eq:recursion}
 \tau_0=1,\qquad \tau_m=1+\kappa\frac{2m}{2m-1}\tau_{m-1}\quad(m\ge1).
\end{equation}
The term $zUh(t)$ in \eqref{eq:log} gives the odd coefficients. For the even coefficients we add the contributions of $-\log(1+t)$ and $-tKh(t)$. Thus
\[
 2\gamma_{2m+1}=(-1)^m\frac{\tau_m U}{2m+1}\quad(m\ge0),\qquad
 2\gamma_{2m}=(-1)^m\left(\frac1m+\frac{\tau_{m-1}K}{2m-1}\right)
 \quad(m\ge1).
\]

\subsubsection*{The first positive sums} Put $c_j=j|\gamma_j|^2-1/j$. Since $K$ is purely imaginary, the two terms in the formula for $2\gamma_{2m}$ are orthogonal. The scalar term contributes exactly $1/(2m)$ to $2m|\gamma_{2m}|^2$. It follows that $c_1=-\kappa$ and
\begin{equation}\label{eq:cj}
 c_{2m}=\frac{2m\alpha\kappa}{(2m-1)^2}\tau_{m-1}^2,\qquad
 c_{2m+1}=\frac{\alpha \tau_m^2-1}{2m+1}\quad(m\ge1).
\end{equation}
In particular, $c_{2m}>0$. By \eqref{eq:recursion}, $\tau_m\ge1+\kappa$ for $m\ge1$, so
\[
 \alpha \tau_m^2-1\ge(1-\kappa)(1+\kappa)^2-1
     =\kappa(1-\kappa-\kappa^2)>0 .
\]
Thus $c_j>0$ for all $j\ge2$. Since $c_1+c_2=\kappa(1-2\kappa)\ge0$, the identity
\[
 \MilinSum_{n+1}-\MilinSum_n=\sum_{j=1}^n c_j
\]
shows that $\MilinSum_n$ increases strictly from $n=3$ onwards.

The first three terms are
\[
 c_1=-\kappa,\qquad c_2=2\kappa(1-\kappa),\qquad
 c_3=\kappa-\tfrac43\kappa^3 ,
\]
so that
\[
 \MilinSum_4=3c_1+2c_2+c_3
   =\kappa\left(2-4\kappa-\tfrac43\kappa^2\right).
\]
Since $c_4>0$ and $\kappa\le1/2$, we also have
\[
 \MilinSum_5=4c_1+3c_2+2c_3+c_4
   >\kappa\left(4-6\kappa-\tfrac83\kappa^2\right)\ge\frac\kappa3>0 .
\]
By monotonicity $\MilinSum_n>0$ for every $n\ge5$.

A positive Milin sum does not force the Robertson sum of the same order to exceed its bound. For $\kappa=1/4$ we have $\MilinSum_4=11/48$, but comparing coefficients in $P^2=A$ gives
\[
 S_4=1+\frac34+\frac{61}{64}+\frac{243}{256}=4-\frac{89}{256}.
\]

\subsubsection*{Growth of the Milin sums} The limiting recurrence in \eqref{eq:recursion} has fixed point $1/\alpha$. Subtracting $1/\alpha=1+\kappa/\alpha$ from \eqref{eq:recursion} and using $\kappa\le1/2$ gives, for $m\ge2$,
\[
 \left|\tau_m-\frac1\alpha\right|
 \le \frac23\left|\tau_{m-1}-\frac1\alpha\right|
                      +\frac1{2m-1}.
\]
Iterate this estimate. The errors from indices at most $m/2$ carry exponentially small weights, and the remaining errors are $O(m^{-1})$ with summable weights. Hence $\tau_m=1/\alpha+O(m^{-1})$. Substitution in \eqref{eq:cj} gives the same leading term for both parities. Summing it yields
\[
 c_j=\frac{\kappa}{\alpha j}+O(j^{-2}),\qquad
 \frac{\MilinSum_n}n=\sum_{j<n}(1-j/n)c_j
             =\frac{\kappa}{1-\kappa}\log n+O(1).
\]
This proves part~\eqref{it:milin} of Theorem~\ref{th:ordered}.

\subsection{The Robertson inequality}\label{sec:root}

We now allow $u$ and $v$ to have a common nonzero scalar part. In \eqref{eq:parameters} let $0<\theta\le\pi/4$ and put
\[
 a=\cos\theta,\qquad b=\sin\theta,\qquad u=a+be,\qquad v=a+be' .
\]
When $\kappa=0$ we have $p_j=u^j$ and $S_n=n$. We study how $S_n$ changes as $e'$ moves away from $e$, assuming $0<\kappa<1$ from now on.

\subsubsection*{The square-root coefficients} Write
\[
 B=A^{-1},\quad \rho=1-az,\quad
 s=\rho^2+b^2z^2=1-2az+z^2,\quad E=\rho^2+\kappa b^2z^2 .
\]
We have $N(B)=s^2$ and $\Scpart B+s=2E$. Applying \eqref{eq:quad} to $B^c$ gives $(B^c+s)^2=4EB^c$. Since $A=B^c/s^2$, the root with $P(0)=1$ is
\begin{equation}\label{eq:P}
 P=\frac{B^c+s}{2s\sqrt E},\qquad \sqrt{E(0)}=1 .
\end{equation}
The two zeros of $s$ lie on the unit circle. The zeros of $E$ have modulus $(a^2+\kappa b^2)^{-1/2}>1$, so the square root in \eqref{eq:P} exists on the full disk.

Let $\Lambda=a+\iu b$ and set
\[
 H=\frac1{\sqrt E},\qquad C=\frac{\rho H}{1-\Lambda z}.
\]
Since $s=(1-\Lambda z)(1-\bar\Lambda z)$, we may write
\[
 C=X+\iu Y,\qquad X=\frac{\rho^2H}{s},\qquad
 Y=\frac{bz\rho H}{s},\qquad H-X=\frac{b^2z^2H}{s}.
\]
Here $H,X,Y$ have real Taylor coefficients. Expanding $B=(\rho-bze)(\rho-bze')$ in \eqref{eq:P} gives
\[
 P=(1-\kappa)X+\kappa H
      +\frac{e+e'}2\,Y-\frac{e\times e'}2\,(H-X).
\]
The two imaginary vectors are orthogonal, and the squared lengths of $(e+e')/2$ and $(e\times e')/2$ are $1-\kappa$ and $\kappa(1-\kappa)$, respectively. Write $H_j=[z^j]H$ and use the same convention for $C,X,Y$. Then
\[
 |p_j|^2=\big((1-\kappa)X_j+\kappa H_j\big)^2
     +(1-\kappa)Y_j^2+\kappa(1-\kappa)(H_j-X_j)^2.
\]
The mixed terms cancel. Since $|C_j|^2=X_j^2+Y_j^2$, we obtain
\begin{equation}\label{eq:orth}
 |p_j|^2=(1-\kappa)|C_j|^2+\kappa H_j^2 .
\end{equation}

\subsubsection*{Failure at order seven} The identities $2EH'=-E'H$ and $(1-\Lambda z)C=\rho H$ give the recurrences
\begin{align}
 jH_j&=(2j-1)aH_{j-1}-(j-1)(a^2+\kappa b^2)H_{j-2},\notag\\
 C_j&=\Lambda C_{j-1}+H_j-aH_{j-1}\qquad(j\ge1),\label{eq:shortrec}
\end{align}
where $H_{-1}=0$ and $H_0=C_0=1$. Take $\theta=\pi/4$, so that $a=b=1/\sqrt2$. The first two steps give
\[
 H_1=\frac1{\sqrt2},\qquad H_2=\frac12-\frac\kappa4,\qquad
 C_1=\frac{1+\iu}{\sqrt2},\qquad C_2=\iu-\frac\kappa4 .
\]
By \eqref{eq:orth},
\[
 |p_1|^2=1-\frac\kappa2,\qquad
 |p_2|^2=1-\frac{3\kappa}4-\frac{3\kappa^2}{16}.
\]
Table~\ref{tab:seven} records the coefficients obtained from \eqref{eq:orth} and \eqref{eq:shortrec} for $1\le j\le6$. In each row we subtract $1$ from \eqref{eq:orth}, divide by $\kappa$ and multiply by $2^{14}$ to clear the denominators. The division is exact since $|p_j|^2=1$ at $\kappa=0$.
\begin{table}[htbp]
\caption{Coefficients of $2^{14}(|p_j|^2-1)/\kappa$ for $\theta=\pi/4$.} \label{tab:seven} \centering \small \renewcommand{\arraystretch}{1.08}
\begin{tabular}{crrrrrr}
\toprule
$j$ & $1$ & $\kappa$ & $\kappa^2$ & $\kappa^3$ & $\kappa^4$ & $\kappa^5$\\
\midrule
1 & $-8192$ & $0$ & $0$ & $0$ & $0$ & $0$\\
2 & $-12288$ & $-3072$ & $0$ & $0$ & $0$ & $0$\\
3 & $-6144$ & $-9216$ & $-512$ & $0$ & $0$ & $0$\\
4 & $5120$ & $-19200$ & $640$ & $-240$ & $0$ & $0$\\
5 & $12800$ & $-29440$ & $3840$ & $-1200$ & $-72$ & $0$\\
6 & $12544$ & $-29120$ & $4480$ & $-3920$ & $28$ & $-35$\\
\midrule
Sum & $3840$ & $-90048$ & $8448$ & $-5360$ & $-44$ & $-35$\\
\bottomrule
\end{tabular}
\end{table}

Since $p_0=1$, the last row gives $2^{14}(S_7-7)/\kappa$. For $0<\kappa\le1/24$ the constant and linear terms sum to at least $3840-90048/24=88$. The higher powers have positive sum because $8448>5360+44+35$. Thus $S_7>7$ throughout this interval. This proves part~\eqref{it:seven} of Theorem~\ref{th:ordered}.

\subsubsection*{Products close to a Koebe rotation} The example at order seven concerns a single order. For $\theta<\pi/4$ we now show that $S_n>n$ for all large $n$, with a threshold that is uniform as $e'$ approaches $e$.

\begin{proposition}\label{prop:large}
For $0<\theta<\pi/4$ fix any number
\[
 0<\kappa_0<\frac{1-2\sin^2\theta}{1+2\cos^2\theta}.
\]
There is an $n_0$ depending only on $\theta,\kappa_0$ such that $S_n(f_{u,v})>n$ whenever $0<\kappa\le\kappa_0$ and $n\ge n_0$.
\end{proposition}
\begin{proof}
We separate the pole of $C$ at $\bar\Lambda$ using
\[
 (\sqrt E-\sqrt{1-\kappa}\,\rho)(\sqrt E+\sqrt{1-\kappa}\,\rho)
   =E-(1-\kappa)\rho^2=\kappa s .
\]
Since $s=(1-\Lambda z)(1-\bar\Lambda z)$, this gives
\begin{equation}\label{eq:rationalize}
 \sqrt{1-\kappa}\,C(z)=\frac1{1-\Lambda z}-\kappa D(z),\qquad
 D(z)=\frac{1-\bar\Lambda z}
 {\sqrt E\,(\sqrt E+\sqrt{1-\kappa}\,\rho)} .
\end{equation}
We claim that $D$ and $H$ are holomorphic and uniformly bounded on a disk of radius greater than one, for $0\le\kappa\le\kappa_0$. Fix $1<R<(a^2+\kappa_0 b^2)^{-1/2}$. On $|z|\le R$, $E$ has no zeros and the branch $\sqrt E$ varies continuously with $\kappa$. For $\kappa>0$, a zero of $\sqrt E+\sqrt{1-\kappa}\,\rho$ would have to be a zero of $s$. At each of the two zeros of $s$ we have $\sqrt E=\pm\sqrt{1-\kappa}\,\rho$. Neither side vanishes, so the sign is fixed by $\kappa=0$, where $\sqrt E=\rho$. Thus the plus sign holds at both zeros. At $\kappa=0$ the sum $\sqrt E+\sqrt{1-\kappa}\,\rho=2\rho$ has no zeros on $|z|\le R$. Compactness and Cauchy's estimate now give
\[
 |D_j|+|H_j|\le C_R R^{-j},\qquad D_j=[z^j]D,
\]
with $C_R$ independent of $\kappa$.

Combining \eqref{eq:orth} and \eqref{eq:rationalize} we find
\[
 \frac{S_n-n}{\kappa}
 =\sum_{j=0}^{n-1}\left(H_j^2+\kappa |D_j|^2
                         -2\Realpart(\bar\Lambda^j D_j)\right).
\]
The coefficient bound gives uniform convergence as $n\to\infty$. The sum of the cross terms tends to $-2\Realpart D(\bar\Lambda)$. At $z=\bar\Lambda$ we have $1-\bar\Lambda^2=2\rho(\bar\Lambda)$, so \eqref{eq:rationalize} gives
\[
 D(\bar\Lambda)=\frac1{(1-\kappa)\rho(\bar\Lambda)},\qquad
 \Realpart D(\bar\Lambda)=\frac1{1-\kappa},
\]
where we used $\Realpart(1/\rho(\bar\Lambda))=1$. To bound the sum of the $H_j^2$ from below, apply Cauchy--Schwarz to $H(a)=\sum_{j\ge0}H_j a^j$. This gives
\[
 \sum_{j\ge0}H_j^2\ge(1-a^2)|H(a)|^2=\frac1{b^2+\kappa a^2}.
\]
It follows that the limit of $(S_n-n)/\kappa$ is at least
\[
 \frac1{b^2+\kappa a^2}-\frac2{1-\kappa}
 \ \ge\ \frac1{b^2+\kappa_0a^2}-\frac2{1-\kappa_0}>0 .
\]
Uniform convergence and this positive lower bound give a common $n_0$ for $0<\kappa\le\kappa_0$. The restriction $\theta<\pi/4$ enters only through this bound, whose limit as $\kappa\downarrow0$ is $1/\sin^2\theta-2$.
\end{proof}

This proves part~\eqref{it:large} of Theorem~\ref{th:ordered}. By Lemma~\ref{lem:chain}, every order with $S_n>n$ also has $\MilinSum_n>0$.

The estimates for $D_j$ and $H_j$ remain valid for $0<\theta\le\pi/4$ and every $\kappa_0<1$. Hence $S_n=n+O(1)$ for each of the products considered here, and $S_n/n\to1$.

In the complex case the odd square-root transform of a univalent function is again univalent. For the products considered here the corresponding regular transform is defined on the whole ball but is not injective. We prove this in Appendix~\ref{app:odd}.

\subsection{A bounded function}\label{sec:bounded} For the products in Section~\ref{sec:root}, $P$ is holomorphic throughout $\DD$ and $S_n/n\to1$. We now construct a bounded function in $\Scal$ for which $P$ has a singularity inside $\DD$ and $S_n/n$ is unbounded.

\begin{theorem}\label{th:bounded}
There exists a bounded function $f\in\Scal$ with $|a_j|<j$ for every $j\ge2$ whose square-root series $P$ has radius of convergence less than one. For some $\eta>1$ it satisfies
\[
 S_n(f)\ge\eta^{2(n-1)}
\]
for infinitely many $n$. Along this subsequence both $S_n(f)/n$ and $\MilinSum_n(f)/n$ tend to $+\infty$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{th:bounded}]
For real $\epsilon$ consider the entire stems
\[
 R_\epsilon(w)=\cos w+\bi\sin w+\epsilon w\bj,\qquad
 \Gamma_\epsilon(w)=w R_\epsilon(w).
\]
The curve $\Gamma_0(x)=xe^{\bi x}$ is simple on $K=[-1,4]$. Indeed, two distinct parameters with equal images would have equal moduli, so they would be $x$ and $-x$ with $0<x\le1$. Equality would then give $e^{2\bi x}=-1$, which is impossible on this interval. Also $\Gamma_0'(x)=e^{\bi x}(1+\bi x)\ne0$. At a real point $x$, the power series about $x$ shows that the real differential acts by right multiplication by $\Gamma_0'(x)$.

It follows that there are $\delta>0$ and $\epsilon_0>0$ such that all the induced maps with $|\epsilon|<\epsilon_0$ are injective in the quaternionic $\delta$-neighborhood of $K$. Otherwise there would be pairs of distinct points with equal images, approaching $K$ as $\epsilon\to0$. By compactness and simplicity of the limiting curve the two points would converge along a subsequence to the same $x\in K$. Put $a=\Gamma_0'(x)$. In a small ball about $x$, the differentials of $\Gamma_\epsilon$ are within $|a|/2$ of right multiplication by $a$ for all sufficiently small $|\epsilon|$. Integrating along the segment from $q'$ to $q$ in this ball gives
\[
 |\Gamma_\epsilon(q)-\Gamma_\epsilon(q')-(q-q')a|
       \le \tfrac12 |a|\,|q-q'|.
\]
This contradicts equality of the two images.

Let $\psi$ map $\DD$ conformally onto the planar $\delta$-neighborhood $\Omega$ of $K$, with $\psi(0)=0$ and $\psi'(0)>0$. Uniqueness of this normalization gives $\psi(\bar z)=\overline{\psi(z)}$. Since $\psi$ is injective, it takes real values only on the real axis. The sign of $\psi'(0)$ then shows that it maps the upper half-disk into the upper half-plane. Its induced map preserves the imaginary direction of every nonreal point and is injective on each slice. Thus it sends $\BB$ injectively into the quaternionic $\delta$-neighborhood of $K$. It follows that $F_\epsilon=(\Gamma_\epsilon\circ\psi)/\psi'(0)$ induces a bounded function $f_\epsilon\in\Scal$ for $|\epsilon|<\epsilon_0$.

Write $a_n(\epsilon)$ for the Taylor coefficients of $f_\epsilon$. The restriction of $f_0$ to $\CC_{\bi}$ is a bounded normalized univalent function. By the equality case of the Bieberbach theorem \cite{deBranges}, $|a_n(0)|<n$ for $n\ge2$. Since the coefficients $a_n(0)$ are bounded, $\inf_{n\ge2}(n-|a_n(0)|)>0$. Moreover
\[
 F_\epsilon-F_0=\epsilon\,\frac{\psi^2}{\psi'(0)}\,\bj ,
\]
and Cauchy's estimate gives $\sup_n|a_n(\epsilon)-a_n(0)|=O(|\epsilon|)$. After decreasing $\epsilon_0$ we therefore have $|a_n(\epsilon)|<n$ for all $n\ge2$ and $|\epsilon|<\epsilon_0$.

Since $N(R_\epsilon)=1+\epsilon^2w^2$ and $\Omega$ is bounded, its square root $s_\epsilon$ with $s_\epsilon(0)=1$ tends uniformly to one on $\Omega$ as $\epsilon\to0$. Choose a small closed disk centered at $\pi$ in $\Omega$ that omits $0$ and contains no other zero of $\cos w+1$. The zero at $\pi$ is double. By Rouch\'e's theorem, for sufficiently small $0<\epsilon<\epsilon_0$ the function $\cos w+s_\epsilon(w)$ has two zeros in this disk, counted with multiplicity. Fix such an $\epsilon$ and one of these zeros, say $w_0$, and let $f=f_\epsilon$.

If $P$ were holomorphic on $\DD$, we could use the factorization
\[
 P(z)^2=A(z)=\frac{\psi(z)}{\psi'(0)z}\,R_\epsilon(\psi(z)).
\]
The scalar factor is holomorphic and zero-free on $\DD$, with value one at zero. Divide $P$ by its normalized square root and compose with $\psi^{-1}$. This gives a holomorphic $T$ on $\Omega$ with $T(0)=1$ and $T^2=R_\epsilon$. Then $N(T)=s_\epsilon$ by the sign at zero. Taking scalar and vector parts in \eqref{eq:quad} yields
\[
 2(\Scpart T)^2=\cos w+s_\epsilon,\qquad
 2(\Scpart T)\Vecpart T=\bi\sin w+\epsilon w\bj .
\]
At $w_0$ the first identity forces $\Scpart T=0$, contradicting the nonzero $\bj$ component in the second.

The Taylor series for $P$ thus has radius less than one. By the Cauchy--Hadamard formula, $|p_k|\ge\eta^k$ for some $\eta>1$ and infinitely many~$k$. For $n=k+1$ with $k$ in this sequence, the definition of $S_n$ and Lemma~\ref{lem:chain} give
\[
 S_n\ge|p_{n-1}|^2\ge\eta^{2(n-1)},\qquad
 \frac{\MilinSum_n}n\ge\log\frac{S_n}n .
\]
Both $S_n/n$ and $\MilinSum_n/n$ tend to $+\infty$ along this subsequence.
\end{proof}

\subsection{The scalar Milin inequality}\label{sec:base} Since $|\Scpart a|\le|a|$ for $a\in\HH$, a weaker version of \eqref{eq:M} is
\begin{equation}\label{eq:scalar}
 \ScalarSum_n(f)=\sum_{k=1}^{n-1}(n-k)
      \left(k|\Scpart\gamma_k|^2-\frac1k\right)\le0.
\end{equation}
The sum is defined for every $f\in\Scal$, and by \eqref{eq:scalarell} the scalar part of the logarithm extends to $\DD$.

For \eqref{eq:products}, write $\Scpart u=\cos\theta_u$ and $\Scpart v=\cos\theta_v$. Factoring $N(1-zu)=(1-e^{\iu\theta_u}z)(1-e^{-\iu\theta_u}z)$ and doing the same for $v$ gives
\[
 2\Scpart\gamma_k=\frac{\cos(k\theta_u)+\cos(k\theta_v)}{k}.
\]
Hence $|\Scpart\gamma_k|\le1/k$, and for these products each summand in \eqref{eq:scalar} is nonpositive. On the whole class $\Scal$ the inequality fails as well.

\begin{theorem}\label{th:scalar}
For each $d\in(0,1)$ there exist $f\in\Scal$ and $c_d>0$ such that
\begin{gather}
 \lim_{n\to\infty}\frac{\ScalarSum_n(f)}n=+\infty,\label{eq:infty}\\
 \lim_{r\uparrow1}(1-r)^2\max_{|q|=r}|f(q)|=d,\qquad
 |a_j|\le(1-c_d)j\quad(j\ge2).\label{eq:separation}
\end{gather}
\end{theorem}

Since $\MilinSum_n(f)\ge\ScalarSum_n(f)$, the full Milin sum divided by $n$ also tends to infinity.

In the rest of this section we reduce the theorem to the construction of an exterior map, which is carried out in Section~\ref{sec:construction}. We write $F(z)=z(1-z)^{-2}W(z)^{-1}$ and put $L=\tfrac12\log N(W)$. Then $\ScalarSum_n(f)/n$ tends to $\tfrac14\mathcal D(L)-L(1)$, where $\mathcal D$ denotes the Dirichlet integral. We construct $W$ from an injective map $G$ of the exterior of the ball. Near $-1$ we perturb $G$ using a thin tube around a long curve, whose parallel segments are arranged over a two-dimensional grid. The perturbation is uniformly small and preserves both injectivity and the quadratic term of $G$ at $1$. At a fixed small scale, increasing the number of segments makes the Dirichlet integral arbitrarily large. We repeat the construction so that later perturbations preserve enough Taylor coefficients of $L$, and obtain $\mathcal D(L)=+\infty$ in the limit.

\subsubsection*{A Dirichlet integral for the scalar logarithm} Consider a stem of the form
\begin{equation}\label{eq:Wform}
 F(z)=\frac{z}{(1-z)^2}W(z)^{-1},\qquad
 W(0)=1,\qquad N(W(z))\ne0\quad(z\in\overline\DD).
\end{equation}
Here $W$ is holomorphic in $\DD$ and continuous on $\overline\DD$. The logarithm of $N(W)$ with value zero at the origin is continuous on the closed disk because $N(W)$ has no zeros there. Write
\[
 L(z)=\tfrac12\log N(W(z))=\sum_{j\ge1}\ell_jz^j .
\]
The coefficients $\ell_j$ are real. By \eqref{eq:scalarell},
\[
 2\sum_{j\ge1}(\Scpart\gamma_j)z^j=-2\log(1-z)-L(z),
 \qquad \Scpart\gamma_j=\frac1j-\frac{\ell_j}2.
\]
In \eqref{eq:scalar} the term $1/j$ cancels after squaring, leaving
\[
 \frac{\ScalarSum_n(f)}n
  =\frac14\sum_{j=1}^{n-1}j(1-j/n)\ell_j^2
     -\sum_{j=1}^{n-1}(1-j/n)\ell_j .
\]
The second sum is the Fej\'er mean of $L$ at $1$ and tends to $L(1)$. For each fixed $j$, the weights $1-j/n$ in the first sum increase to one as $n\to\infty$. Orthogonality of the powers of $z$ on concentric disks gives
\begin{equation}\label{eq:dirichlet}
 \mathcal D(L):=\frac1\pi\int_{\DD}|L'(z)|^2\,\dd A(z)
                  =\sum_{j\ge1}j\ell_j^2,
\end{equation}
where $\dd A$ denotes planar area. By monotone convergence,
\begin{equation}\label{eq:energylimit}
 \lim_{n\to\infty}\frac{\ScalarSum_n(f)}n
     =\frac14\mathcal D(L)-L(1).
\end{equation}
Thus \eqref{eq:infty} holds precisely when $\mathcal D(L)=+\infty$.

\subsubsection*{The initial exterior map} Functions in $\Scal$ arise as inverses of injective maps of the exterior of the ball. We will construct a continuous injective map $G$ on the closed exterior $\mathcal E=\{q\in\HH:|q|\ge1\}$, slice regular for $|q|>1$, with $G(q)=q+O(q^{-1})$ at infinity. In the central variable set
\begin{equation}\label{eq:ext}
 M(z)=G(1/z)-G(1),\qquad W(z)=\frac{zM(z)}{(1-z)^2}.
\end{equation}
Since $z\mapsto1/z$ preserves each slice, the map induced by $M$ is $q\mapsto G(q^{-1})-G(1)$. It is injective and omits zero on the punctured ball. Hence $F=M^{-1}$ induces a function in $\Scal$ by Lemma~\ref{lem:inverse}, and $F$ has the form \eqref{eq:Wform} once we check the conditions on $W$ at the boundary.

Fix $0<d<1$. Choose nonnegative real numbers $b_j$, only finitely many of them nonzero, with $b_1b_2>0$ and
\begin{equation}\label{eq:weights}
 \sum_{j\ge1}jb_j=1,\qquad \sum_{j\ge1}\frac{j(j+1)}2b_j=\frac1d.
\end{equation}
To do this, regard $jb_j$ as probability weights. Choose an integer $J>2$ with $(J+1)/2>1/d$. Give $j=2$ a small positive weight, then distribute the remaining mass between $1$ and $J$ so that the mean of $(j+1)/2$ is $1/d$. Both remaining weights are positive if the weight at $2$ is small enough.

Set
\[
 G_0(q)=q+\sum_{j\ge1}q^{-j}b_j,\qquad
 W_0(z)=\frac{z(G_0(1/z)-G_0(1))}{(1-z)^2}.
\]
By \eqref{eq:weights}, $G_0'(1)=0$ and $G_0''(1)=2/d$. Hence the singularity of $W_0$ at $1$ is removable and $W_0(1)=1/d$. To check that $W_0$ has no zeros elsewhere in the closed disk, expand the numerator and cancel one factor of $1-z$. This gives
\begin{equation}\label{eq:renew}
 (1-z)W_0(z)=1-p(z),\qquad
 p(z)=\sum_{j\ge1}b_j(z+z^2+\cdots+z^j).
\end{equation}
The coefficients of $p$ are nonnegative, sum to one and are positive in degrees one and two. Thus $p(z)=1$ with $|z|\le1$ forces $z=1$.

\subsubsection*{A lower bound for distances} Since $G_0'(1)=0$, there is no positive lower bound for $|G_0(q)-G_0(q')|/|q-q'|$ near $1$. We therefore use the weight
\[
 \Delta_1(q,q')=\bigl(|1-q^{-1}|^2+|1-(q')^{-1}|^2\bigr)|q-q'|.
\]
\begin{lemma}\label{lem:base}
There exists $c_0>0$ such that $|G_0(q)-G_0(q')|\ge c_0\Delta_1(q,q')$ for $q,q'\in\mathcal E$.
\end{lemma}
\begin{proof}
Let $\xi=q-q'$. Factoring the difference of the inverse powers without changing the order of the factors gives
\[
 G_0(q)-G_0(q')=\xi-\sum_j b_j\sum_{k=1}^j T_{jk}\xi,\qquad
 T_{jk}\xi=q^{-k}\xi(q')^{-(j+1-k)} .
\]
Since $|q|,|q'|\ge1$, each $T_{jk}$ has norm at most one. For any such operator $T$ we have
\[
 2\xi\cdot(\xi-T\xi)=|\xi-T\xi|^2+|\xi|^2-|T\xi|^2\ge |\xi-T\xi|^2 .
\]
Using $\sum_j jb_j=1$, we obtain
\[
 \xi\cdot(G_0(q)-G_0(q'))\ge
       \tfrac12\sum_j b_j\sum_{k=1}^j|\xi-T_{jk}\xi|^2 .
\]
It suffices to keep the three terms with $j=1,2$. Indeed, $T_{22}\xi=q^{-1}T_{11}\xi$, so
\[
 (1-q^{-1})\xi=(\xi-T_{22}\xi)-q^{-1}(\xi-T_{11}\xi).
\]
Taking norms and using $T_{21}\xi=(T_{11}\xi)(q')^{-1}$ for the second estimate gives
\begin{align*}
 |1-q^{-1}|\,|\xi|&\le |\xi-T_{22}\xi|+|\xi-T_{11}\xi|,\\
 |1-(q')^{-1}|\,|\xi|&\le |\xi-T_{21}\xi|+|\xi-T_{11}\xi|.
\end{align*}
Squaring and adding shows that the sum of the three squares is at least $|\xi|\Delta_1(q,q')/4$. For $\xi\ne0$, divide the resulting bound on $\xi\cdot(G_0(q)-G_0(q'))$ by $|\xi|$ and apply Cauchy--Schwarz. This proves the lemma with $c_0=\min(b_1,b_2)/8$.
\end{proof}

Each perturbation of $G_0$ will vanish to third order at $1$, so it will preserve the quadratic term there. We confine its large derivatives to a neighborhood of $-1$, where Lemma~\ref{lem:base} gives a lower bound proportional to $|q-q'|$.

\section{Construction of the exterior map}\label{sec:construction}

We now complete the proof of Theorem~\ref{th:scalar}. We first construct a perturbation with a long image in a bounded region, then insert rescaled copies of it into $G_0$ near $-1$, and finally pass to the limit.

\subsection{A long tube in a bounded region}\label{sec:tube}

We need a slice regular perturbation whose size stays bounded as the length of its image along the real axis increases. We construct it from a curve that runs back and forth along $m^2$ parallel segments. The length of the curve is of order $m^2$, while the spacing between adjacent segments is of order $1/m$. Here we work with a model $B_m$ whose large derivatives are concentrated near $1$. Section~\ref{sec:insert} moves it to $-1$ by an affine change of variables. The main point is a lower bound for the distances between values of $Q+B_m(Q)$ that does not depend on $m$.

\subsubsection*{The center curve} For an integer $m\ge2$ let
\[
 h=\frac{1}{10m},\qquad v=\delta h,
\]
where $\delta>0$ is a small absolute constant. The number $h$ is the grid spacing and $v$ will be the speed along the curve.

In the plane spanned by $\bi,\bj$, list the vertices $\{jh\bi+kh\bj:0\le j,k<m\}$ row by row, reversing direction after each row. Denote them by $P_1=0,\ldots,P_{m^2}$. Over each vertex draw a segment parallel to the real axis from level $1/4$ to level $1/2$ (Figure~\ref{fig:tube}). Traverse the first segment in the decreasing direction and alternate directions thereafter. Join consecutive segments by outward semicircles of radius $h/2$. At a turn starting at $a+P_i$, let $s=\pm1$ be the incoming real velocity and put $U=(P_{i+1}-P_i)/h$. The arc is
\[
 a+P_i+\frac h2\bigl(s\sin t+(1-\cos t)U\bigr),\qquad 0\le t\le\pi .
\]
Extend the first and last segments along their respective lines. Parametrize the curve by arc length, with $\chi(\sigma)=1-\sigma$ for $\sigma\le3/4$. The first segment starts at $\sigma=1/2$. Adding the lengths of the $m^2$ segments and $m^2-1$ turns, we reach the end of the last segment at
\[
 S=\frac12+\frac{m^2}4+(m^2-1)\frac{\pi h}2,\qquad T=S/v .
\]
Here $T$ is the time to reach this endpoint at speed $v$ starting from $\chi(0)$. The tangents agree at the joins, so $\chi$ is $C^1$ with $|\chi'|=1$. The curvature on each turn is $2/h$, which also bounds the Lipschitz constant of $\chi'$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \begin{scope}
  \node at (1.65,3.97) {Transverse projection};
  \foreach \j in {0,1,2,3} {
   \draw[guide] (0,{1.05*\j})--(3.15,{1.05*\j});
   \draw[guide] ({1.05*\j},0)--({1.05*\j},3.15);
  }
  \draw[deepblue,very thick,->] (0,0)--(3.15,0)--(3.15,1.05)
    --(0,1.05)--(0,2.10)--(3.15,2.10)--(3.15,3.15)--(.08,3.15);
  \foreach \j in {0,1,2,3} {
   \foreach \k in {0,1,2,3} {
    \fill[deepblue] ({1.05*\j},{1.05*\k}) circle[radius=2pt];
   }
  }
  \draw[<->] (0,-.37)--(1.05,-.37) node[midway,below] {$h$};
  \node[left] at (-.02,0) {$P_1$};
  \node[right] at (3.18,0) {$P_4$};
  \node[left] at (-.02,3.15) {$P_{16}$};
  \node[right] at (3.18,1.05) {$P_5$};
 \end{scope}
 \begin{scope}[shift={(5.75,0)}]
  \node at (2.65,3.97) {Straight parts and turns};
  \draw[guide,dashed] (.55,-.2)--(.55,3.42);
  \draw[guide,dashed] (4.85,-.2)--(4.85,3.42);
  \node[below] at (.55,-.23) {$1/4$};
  \node[below] at (4.85,-.23) {$1/2$};
  \foreach \y in {0,1.05,2.1,3.15} {
    \draw[sea!17,line width=6pt] (.55,\y)--(4.85,\y);
    \draw[sea,very thick] (.55,\y)--(4.85,\y);
  }
  \draw[warm,very thick] (.55,0) arc[start angle=-90,end angle=-270,radius=.525cm];
  \draw[warm,very thick] (4.85,1.05) arc[start angle=-90,end angle=90,radius=.525cm];
  \draw[warm,very thick] (.55,2.1) arc[start angle=-90,end angle=-270,radius=.525cm];
  \foreach \y in {0,2.1} {\draw[sea,very thick,->] (3.2,\y)--(2.2,\y);}
  \foreach \y in {1.05,3.15} {\draw[sea,very thick,->] (2.2,\y)--(3.2,\y);}
  \node[above] at (2.7,3.20) {real direction};
  \draw[<->,warm] (.55,.525)--(.55,1.05);
  \node[right,warm] at (.60,.72) {$h/2$};
 \end{scope}
\end{tikzpicture}
\caption{The center curve for $m=4$. Each dot on the left represents one straight part parallel to the real axis. The right panel shows the first four parts in their common plane, with the transverse spacing enlarged. The turns alternate between the two ends.} \label{fig:tube}
\end{figure}

For $\sigma,\sigma'\le S$ the curve satisfies
\begin{equation}\label{eq:chord}
 |\chi(\sigma)-\chi(\sigma')|
 \ge\min\{h/10,\,|\sigma-\sigma'|/3\}.
\end{equation}
To prove this, suppose the chord is shorter than $h/10$. Different straight segments are at least $h$ apart. Turns at the same end project onto disjoint grid edges at least $h$ apart, and turns at opposite ends are separated by at least $1/4$. A turn and a segment that it does not meet are at least $h$ apart in the transverse plane.

The two points must therefore lie on the same piece or on a segment and an adjoining turn. On a semicircle the arc length is at most $\pi/2$ times the chord length. In the second case the displacements from the common endpoint have nonpositive dot product because the turn is outward. Each displacement is therefore at most the chord length, so the arc length is at most $1+\pi/2<3$ times that length.

\subsubsection*{Smoothing the curve} Let $g(x)=\chi(vx)$. Its speed is $v$ and $g'$ has Lipschitz constant at most $2v^2/h=2\delta v$. To approximate $g$ by an entire stem, convolve it with a Gaussian. Set
\[
 \Gamma(\zeta)=\frac1{\sqrt\pi}\int_{\RR}
                e^{-(\zeta-t)^2}g(t)\,\dd t .
\]
The curve has at most linear growth, so the integral defines an entire stem. For $\zeta=x+\iu y$ with $|y|\le\pi/2$,
\begin{align}
 \|\Gamma(\zeta)-g(x)-\iu y g'(x)\|&\le C\delta v,\notag\\
 \|\Gamma'(\zeta)-g'(x)\|&\le C\delta v .\label{eq:gauss}
\end{align}
Here and below $C$ denotes an absolute constant that may change from line to line. For the first estimate, subtract the tangent line $g(x)+(t-x)g'(x)$ inside the integral. Its Gaussian integral, including the normalizing factor, is $g(x)+\iu y g'(x)$. The remainder is bounded by $\delta v(t-x)^2$, and the kernel has modulus $e^{y^2-(x-t)^2}$. For the second estimate, integration by parts gives the same convolution with $g'$ in place of $g$. Now use $|g'(t)-g'(x)|\le2\delta v|t-x|$.

For the induced map on the quaternionic strip $\Sigma=\{\zeta\in\HH:|\Vecpart\zeta|\le\pi/2\}$, write $\mathcal R_a\xi=\xi a$. Then
\begin{align}
 |\Gamma(x+Iy)-g(x)-Iy g'(x)|&\le C\delta v,\notag\\
 \|\dd\Gamma_{x+Iy}-\mathcal R_{g'(x)}\|_{\rm op}
       &\le C\delta v .\label{eq:realgauss}
\end{align}
The first estimate follows from \eqref{eq:stem}. For the second, write $\Gamma(x+\iu y)=\alpha+\iu\beta$ and suppose $y\ne0$. On $\Span_{\RR}(1,I)$ the differential acts by right multiplication by $\partial_x\alpha+I\partial_x\beta$. On the orthogonal complement, varying $I$ in \eqref{eq:stem} gives right multiplication by $\beta/y$. Since $\beta(x,0)=0$ and $\partial_y\beta=\partial_x\alpha$,
\[
 \frac{\beta(x,y)}{y}=\int_0^1\partial_x\alpha(x,ty)\,\dd t.
\]
Thus \eqref{eq:gauss} controls both parts of the differential. At $y=0$ the estimate follows by continuity. In particular, for small $\delta$ the map $\Gamma$ is $2v$-Lipschitz on the convex strip $\Sigma$.

\subsubsection*{A perturbation near the boundary} The logarithmic coordinate
\[
 \zeta=Z(w)=-\log(1-w^{-1}),\qquad
 w(\zeta)=(1-e^{-\zeta})^{-1},\qquad R=1+2e^{-T}.
\]
stretches a small neighborhood of $w=1$ in the exterior of the ball into a long region of bounded transverse width. The smoothed curve can therefore be traversed within a small part of the exterior. We choose the logarithm that vanishes at infinity. These maps preserve each slice. For $|w|\ge R$ we have
\[
 -\log2\le x=\Scpart\zeta\le\log(1+e^T/2)<T,\qquad
 |\Vecpart\zeta|\le\pi/2 .
\]
Indeed, $1-w^{-1}$ lies in the right half-plane in its slice, and its modulus is between $1-1/R$ and $1+1/R$. For $Q\in\mathcal E$ set
\begin{equation}\label{eq:model}
 B_m(Q)=R^{-1}\bigl(\Gamma(Z(RQ))-\Gamma(0)\bigr).
\end{equation}

\begin{lemma}\label{lem:model}
For sufficiently small fixed $\delta$ there are constants $c_*,C_*>0$ independent of $m$ such that for $Q,Q'\in\mathcal E$,
\begin{equation}\label{eq:modelbounds}
 |Q+B_m(Q)-Q'-B_m(Q')|\ge c_*|Q-Q'|,\qquad |B_m(Q)|\le C_* .
\end{equation}
The function $B_m$ is slice regular on a neighborhood of the closed exterior, vanishes at infinity, and for $|Q|,|Q'|\ge2$ satisfies
\begin{equation}\label{eq:far}
 |B_m(Q)|\le C_*/|Q|,\qquad
 |B_m(Q)-B_m(Q')|\le C_*\frac{|Q-Q'|}{|Q|\,|Q'|}.
\end{equation}
\end{lemma}

\begin{proof}
Since $Z$ preserves each slice, $B_m$ is slice regular for $|Q|>1/R$ and vanishes at infinity. The curve is bounded uniformly in $m$ for $-v\log2\le\sigma\le S$. Thus \eqref{eq:realgauss} bounds $B_m$ and Cauchy's formula on $|Q|=1$ bounds its Laurent coefficients. For $|Q|,|Q'|\ge2$ we have
\[
 |Q^{-j}-(Q')^{-j}|\le j\,2^{1-j}
                 \frac{|Q-Q'|}{|Q|\,|Q'|}.
\]
Summing the series for $B_m$ and its differences gives \eqref{eq:far}.

For the lower bound write $w_i=RQ_i$, $\zeta_i=Z(w_i)$ and $x_i=\Scpart\zeta_i$, with $x_1\le x_2$. Write $\Delta$ for differences, as in $\Delta\Gamma=\Gamma(\zeta_2)-\Gamma(\zeta_1)$. By \eqref{eq:model} we need to show that $|\Delta w+\Delta\Gamma|\ge c|\Delta w|$ uniformly in $m$. On the initial straight part we use the direction of the curve. Near the turns we use \eqref{eq:chord}, and pairs in different regions are separated by a fixed distance.

Put $E(\zeta)=e^{-\zeta}=1-w^{-1}$. At $\zeta=x+Iy$ its differential acts on $\Span_{\RR}(1,I)$ by right multiplication by $-e^{-x-Iy}$, and on the orthogonal complement by multiplication by $-e^{-x}\sin(y)/y$. It has norm at most $e^{-x}$. The symmetric part acts on the two planes by the scalars $-e^{-x}\cos y$ and $-e^{-x}\sin(y)/y$, both nonpositive on $\Sigma$. Integrating along the segment joining $\zeta_1$ to $\zeta_2$ gives
\[
 \Delta E\cdot\Delta\zeta
 =\int_0^1\bigl(\dd E_{\zeta_1+t\Delta\zeta}\Delta\zeta\bigr)
       \cdot\Delta\zeta\,\dd t\le0 .
\]

\medskip\noindent \emph{Before the first turn.} Suppose $x_2\le10$. On the compact part of $\Sigma$ where $-\log2\le x\le10$, the map $E$ is injective. Indeed, $|E|$ gives $x$, and the unit quaternion $E/|E|=\cos y-I\sin y$ determines $Iy$ for $|y|\le\pi/2$. The differential is invertible throughout this set. It follows that $|\Delta E|\ge c|\Delta\zeta|$ for nearby points, and compactness gives the same estimate away from the diagonal. Since $E=1-w^{-1}$, we obtain
\[
 |\Delta\Gamma|\le2v|\Delta\zeta|\le Cv|\Delta E|
     =Cv\frac{|\Delta w|}{|w_1||w_2|}\le Cv|\Delta w|.
\]
For small $\delta$ this is at most $|\Delta w|/2$.

Suppose next that $5\le x_1\le x_2\le3/(4v)$. Along the whole segment in $\Sigma$ we have $g'=-v$ and $|E|\le e^{-5}$. Expanding $w=1+E+E^2+\cdots$ and estimating differences of powers gives
\[
 |\Delta w-\Delta E|\le
       \bigl((1-e^{-5})^{-2}-1\bigr)|\Delta E|
       \le |\Delta E|/50 .
\]
By \eqref{eq:realgauss}, $|\Delta\Gamma+v\Delta\zeta| \le C\delta v|\Delta\zeta|$. The vectors $\Delta E$ and $-v\Delta\zeta$ have nonnegative dot product. Hence
\[
 |\Delta w+\Delta\Gamma|\ge
 \frac{|\Delta E|+v|\Delta\zeta|}{\sqrt2}
       -\frac{|\Delta E|}{50}-C\delta v|\Delta\zeta|
 \ge c|\Delta w| .
\]

\medskip\noindent \emph{Near the turns.} Suppose $x_1\ge1/(4v)$. The series for $w(\zeta)$ shows that $w(\zeta)-1$ and its differential are $O(e^{-1/(4v)})$ throughout this part of the strip. If $x_2-x_1\le20$, then $|g'(x)-g'(x_1)|\le40\delta v$ on $[x_1,x_2]$. By \eqref{eq:realgauss}, the differential of $w+\Gamma$ along the segment differs from right multiplication by $g'(x_1)$ by at most $C\delta v+Ce^{-1/(4v)}$. For small $\delta$ this is less than $v/2$. Since $|g'(x_1)|=v$, integrating along the segment gives
\[
 |\Delta w+\Delta\Gamma|\ge v|\Delta\zeta|/2,\qquad
 |\Delta w|\le Ce^{-1/(4v)}|\Delta\zeta|.
\]
If $x_2-x_1>20$, then \eqref{eq:chord} gives $|g(x_1)-g(x_2)|\ge20v/3$ once $h/10\ge20v/3$. By \eqref{eq:realgauss} each $\Gamma(\zeta_i)$ is within $2v$ of $g(x_i)$. Thus $|\Delta\Gamma|\ge 8v/3$, whereas $|\Delta w|\le Ce^{-1/(4v)}$. Both cases give the required bound.

\medskip\noindent \emph{Pairs in different regions.} If $x_1\le5$ and $x_2\ge10$, then $g(x_1)=1+O(v)$ and $|w_2-1|\le2e^{-10}$. Consequently
\[
 |\Delta w+\Delta\Gamma|\ge |w_1-g(x_2)|-2e^{-10}-Cv.
\]
We have $|w_1-1|\ge e^{-5}/(1+e^{-5})>1/160$. For $x_2\le3/(4v)$, $t=g(x_2)$ lies in $[1/4,1]$. Since $1-t\le |w_1-t|$, we get $|w_1-t|\ge |w_1-1|/2$. For $x_2>3/(4v)$ the grid construction gives $|g(x_2)|<3/5$, so $|w_1-g(x_2)|\ge(2/5)|w_1|$. In either case $|w_1-g(x_2)|\ge |w_1-1|/5$. Since $|w_1-1|>1/160$, the error terms leave a fixed positive multiple of $|w_1-1|$ for sufficiently small $\delta$. This controls $|\Delta w|\le|w_1-1|+2e^{-10}$.

The only remaining case is $5<x_1<1/(4v)$ and $x_2>3/(4v)$. Here $g(x_1)>3/4$ while $|g(x_2)|<3/5$. Each $w_i$ is within $1/100$ of $1$ and each $\Gamma(\zeta_i)$ is within $2v$ of $g(x_i)$. Hence $|\Delta w+\Delta\Gamma|$ is bounded below by a positive constant, while $|\Delta w|\le2/100$. This completes the proof.
\end{proof}

\subsection{Inserting the tubes}\label{sec:insert}

We modify an exterior map $G$ near $-1$ repeatedly. At each step we keep finitely many Laurent coefficients of $G$, which preserves the part of the Dirichlet integral already obtained, and the Taylor polynomial of degree two at $1$, which preserves the growth of $f$.

Throughout, $G$ is slice regular on a neighborhood of $\mathcal E$, with $G(q)=q+O(q^{-1})$ at infinity. We also require $G-G_0$ to vanish to third order at $1$ and
\begin{equation}\label{eq:weighted}
 |G(q)-G(q')|\ge c_G\Delta_1(q,q')\qquad(q,q'\in\mathcal E)
\end{equation}
for some $c_G>0$. We call such a map $G$ \emph{admissible}. The initial map $G_0$ is admissible by Lemma~\ref{lem:base}.

For any admissible $G$, the stem $W$ in \eqref{eq:ext} satisfies $W(0)=1$ and $W(1)=1/d$. Moreover, $G(q)-G(1)$ vanishes on $\mathcal E$ only at $1$. By Lemma~\ref{lem:spheres}, $N(W)$ has no zeros on $\overline\DD$. Thus the scalar logarithm $L=\tfrac12\log N(W)$ is well defined, with $L(0)=0$.

\subsubsection*{The perturbations} Fix an admissible map $G$ and an integer $k\ge1$. At $-1$ the differential of $G$ is right multiplication by $a=G'(-1)$, and $a\ne0$ by \eqref{eq:weighted}. The derivative of the scalar logarithm along the straight segments of the curve will be governed by a scalar part, which must not vanish. We therefore choose $a_*$ close to $a$ with
\begin{equation}\label{eq:tilt}
 |a-a_*|<c_*|a_*|/8,\qquad
 \eta:=|\Scpart(W(-1)^{-1}a_*)|>0 .
\end{equation}
This is possible because $\Scpart(W(-1)^{-1}a_*)$ is a nonzero real linear functional of $a_*$, whose kernel is a hyperplane.

For $0<\lambda<1/4$ and $m\ge2$ define
\begin{equation}\label{eq:zoom}
 Q=1-\frac{q+1}{\lambda},\qquad D_0(q)=-\lambda B_m(Q)a_* .
\end{equation}
This affine map takes $-1$ to the point $1$ near which the model of Section~\ref{sec:tube} is concentrated. For $|q|\ge1$, the reverse triangle inequality gives $|q+1-\lambda|\ge\lambda$, so $|Q|\ge1$ (Figure~\ref{fig:insert}). Thus $B_m(Q)$ is defined for every $q\in\mathcal E$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.15cm,y=1.15cm,>=stealth,font=\small]
 \fill[deepblue!5] (0,0) circle[radius=1.8];
 \draw[deepblue,thick] (0,0) circle[radius=1.8];
 \fill[warm!16] (-1.35,0) circle[radius=.45];
 \draw[warm,thick] (-1.35,0) circle[radius=.45];
 \draw[black!58,->] (-2.55,0)--(2.55,0);
 \draw[black!58,->] (0,-2.08)--(0,2.08);
 \fill[warm] (-1.8,0) circle[radius=2pt];
 \fill[deepblue] (1.8,0) circle[radius=2pt];
 \fill[warm] (-1.35,0) circle[radius=1.3pt];
 \node[below left] at (-1.8,0) {$-1$};
 \node[below right] at (1.8,0) {$1$};
 \node[deepblue] at (.78,1.03) {$|q|<1$};
 \draw[warm,thin] (-1.668,.318)--(-2.35,1.0) node[above left=-2pt] {$|Q|=1$};
 \draw[warm,thin] (-1.33,-.05)--(-.95,-.85) node[below=-1pt] {$-1+\lambda$};
\end{tikzpicture}
\caption{The change of variables $Q=1-(q+1)/\lambda$ in a complex slice. The circle $|Q|=1$ has center $-1+\lambda$ and radius $\lambda$. It is internally tangent to the unit circle at $-1$, so $|q|\ge1$ implies $|Q|\ge1$.} \label{fig:insert}
\end{figure}

We now correct $D_0$ so that the first $k$ Laurent coefficients and the Taylor polynomial of degree two at $1$ do not change. Remove the first $k$ inverse powers from $D_0$ and denote the remainder by $H$. Let $T_2(t)$ be the Taylor polynomial of degree two of $t^{-k-1}H(1/t)$ at $t=1$, and set
\[
 D(q)=H(q)-q^{-k-1}T_2(q^{-1}).
\]
Since $D(1/t)$ is $t^{k+1}$ times the Taylor remainder, $D(1)=D'(1)=D''(1)=0$. The correction involves only finitely many powers, and we write
\begin{equation}\label{eq:correction}
 D(q)-D_0(q)=\sum_{\nu=1}^{k+3}q^{-\nu}d_\nu .
\end{equation}
When the dependence on the parameters matters, we write $D_{\lambda,m}$ for $D$ and put $G_{\lambda,m}=G+D_{\lambda,m}$. Constants with subscripts $G$ and $k$ may also depend on the fixed choice of $a_*$, but never on $\lambda$ or $m$.

\subsubsection*{Preservation of injectivity} The first lemma shows that a perturbed map is again admissible and can be kept close to $G$.

\begin{lemma}\label{lem:preserve}
For every $\epsilon>0$ there is $\lambda_0>0$ such that for all $0<\lambda\le\lambda_0$ and all $m\ge2$ the map $G_{\lambda,m}$ is admissible, with a constant in \eqref{eq:weighted} independent of $m$. The coefficients of $q^{-1},\ldots,q^{-k}$ in $D_{\lambda,m}$ vanish, and $D=D_{\lambda,m}$ satisfies
\begin{equation}\label{eq:small}
 \sup_{q\in\mathcal E}|D(q)|\le\epsilon,\qquad
 \sup_{|z|\le1}\left\|\frac{zD(1/z)}{(1-z)^3}\right\|\le\epsilon.
\end{equation}
Moreover, the coefficients in \eqref{eq:correction} satisfy $|d_\nu|\le C_{G,k}\lambda^2$.
\end{lemma}

\begin{proof}
All estimates below are uniform in $m$. We first bound the correction and prove \eqref{eq:small}.

Lemma~\ref{lem:model} gives $|D_0|\le C_G\lambda$ on $\mathcal E$. For fixed $r>0$ and $\lambda<r/4$, the inequality $|q+1|\ge r$ implies $|Q|\ge r/(2\lambda)$. By \eqref{eq:far},
\begin{equation}\label{eq:away}
 |D_0(q)|\le C_{G,r}\lambda^2,\qquad
 |D_0(q)-D_0(q')|\le C_{G,r}\lambda^2|q-q'|
\end{equation}
when $|q+1|,|q'+1|\ge r$. These estimates also hold on a fixed small ball about $1$, including the part inside the unit ball, because $|Q|$ is large there. The same bounds on the size of $D_0$ hold for its stem. Indeed, \eqref{eq:stem} recovers the two components of the stem by adding and subtracting the values at $x+Iy$ and $x-Iy$.

Each of the $k$ coefficients removed from $D_0$ is $O_{G,k}(\lambda^2)$ by Cauchy's formula on $|q|=2$ and \eqref{eq:away}. Cauchy's estimates near $1$ show that the coefficients of $T_2$ are also $O_{G,k}(\lambda^2)$. This gives the bound on $d_\nu$. Thus $D-D_0$ has both supremum norm and Lipschitz constant $O_{G,k}(\lambda^2)$ on $\mathcal E$, using $|q^{-j}-(q')^{-j}|\le j|q-q'|$ there. On a smaller fixed ball about $1$, the Taylor series of $D$ starts in degree three. Bounding its coefficients by Cauchy's estimates and taking differences of powers of $q-1$ gives
\begin{equation}\label{eq:flat}
 |D(q)-D(q')|\le
 C_{G,k}\lambda^2\bigl(|q-1|^2+|q'-1|^2\bigr)|q-q'| .
\end{equation}
The same Taylor series bounds $zD(1/z)/(1-z)^3$ by $O_{G,k}(\lambda^2)$ near $z=1$. Away from $1$ the uniform bound $D=O_{G,k}(\lambda)$ suffices. Hence a small enough $\lambda$ gives both estimates in \eqref{eq:small}.

\medskip\noindent It remains to check \eqref{eq:weighted}. We begin near the two real boundary points. By \eqref{eq:tilt} we can choose $r>0$ so small that the differential of $G(q)-qa_*$ has norm at most $c_*|a_*|/4$ for $|q+1|\le r$. For two points in this ball use
\[
 qa_*+D_0(q)=(\lambda-1)a_*-\lambda\bigl(Q+B_m(Q)\bigr)a_* .
\]
By \eqref{eq:modelbounds} and $\lambda|Q-Q'|=|q-q'|$, differences of this expression have modulus at least $c_*|a_*||q-q'|$. Adding $G-qa_*$ and $D-D_0$ reduces this lower bound by at most half for small $\lambda$. This implies \eqref{eq:weighted} there since $\Delta_1(q,q')\le8|q-q'|$.

For two points near $1$, use $|q-1|=|q||1-q^{-1}|$ in \eqref{eq:flat}. The change in the difference is at most $C_{G,k}\lambda^2\Delta_1(q,q')$, which is less than half the bound in \eqref{eq:weighted} for small $\lambda$.

For the remaining pairs, at least one point stays a fixed distance from $1$, so $\Delta_1(q,q')\ge c|q-q'|$ for some $c>0$. If both points are at least $r/2$ from $-1$, use \eqref{eq:away} with $r/2$ and the Lipschitz estimate for $D-D_0$. Otherwise one point is within $r/2$ of $-1$ and the other is outside the ball of radius $r$. Then $|q-q'|\ge r/2$ and the uniform bound on $D$ suffices. This proves \eqref{eq:weighted} for $G_{\lambda,m}$, with a constant independent of $m$.
\end{proof}

\subsubsection*{Growth of the Dirichlet integral} For $0<\lambda\le\lambda_0$ let $W_{\lambda,m}$ be the stem given by \eqref{eq:ext} for $G_{\lambda,m}$, and put $L_{\lambda,m}=\tfrac12\log N(W_{\lambda,m})$. This is well defined because $G_{\lambda,m}$ is admissible.

\begin{lemma}\label{lem:energy}
There is $\lambda_1\in(0,\lambda_0]$ such that for every fixed $0<\lambda\le\lambda_1$,
\[
 \mathcal D(L_{\lambda,m})\longrightarrow+\infty\qquad(m\to\infty).
\]
\end{lemma}
\begin{proof}
We write $\widetilde W=W_{\lambda,m}$ and $\widetilde L=L_{\lambda,m}$. We use complex variables. In the $\zeta$-plane take the rectangles given by
\[
 \zeta=x+\iu y,\qquad 1/(2v)\le x\le T-2,\qquad |y|\le1,
\]
with $vx$ restricted to the straight segments of $\chi$. The lower cutoff starts at the first segment, and the upper cutoff keeps us away from the end of the last segment. Make the holomorphic substitution
\begin{equation}\label{eq:sub}
 Q=\frac{1}{R(1-e^{-\zeta})},\qquad
 q=-1+\lambda(1-Q),\qquad z=1/q .
\end{equation}
We first check that these rectangles map into $\DD$. For large $m$, the geometric series gives
\[
 \Realpart\frac1{1-e^{-\zeta}}
 \ge1+e^{-x}\cos1-\frac{e^{-2x}}{1-e^{-x}}>1+2e^{-T}=R .
\]
Indeed, $e^{-x}\le e^{-1/(2v)}$ tends uniformly to zero, while $e^{-x}\ge e^{2-T}$ and $e^2\cos1>2$. Thus $\Realpart Q>1$, $\Realpart q<-1$ and $|z|<1$. The exponential is injective on $|y|\le1$ and the remaining maps in \eqref{eq:sub} are fractional linear, so the substitution is injective on the union of the rectangles. Differentiating \eqref{eq:sub} gives
\[
 |z+1|+|z'(\zeta)|+|q'(\zeta)|\le C\lambda e^{-x}.
\]

Since $Z(RQ)=\zeta$, \eqref{eq:model} and \eqref{eq:zoom} give
\[
 D_0(q(\zeta))=-\frac{\lambda}{R}
             \bigl(\Gamma(\zeta)-\Gamma(0)\bigr)a_*,
 \qquad
 \widetilde W(z)=W(z)+\frac{zD(q)}{(1-z)^2}.
\]
In the last expression the derivative of $W(z(\zeta))$ is $O_G(\lambda e^{-x})$. The scalar factor $z/(1-z)^2$ equals $-1/4$ at $-1$, and its derivative with respect to $\zeta$ is also $O(\lambda e^{-x})$. By \eqref{eq:correction} and Lemma~\ref{lem:preserve}, the correction $D-D_0$ contributes $O_{G,k}(\lambda^2|q'(\zeta)|)$ upon differentiation. It follows that
\begin{align}
 \widetilde W(z(\zeta))&=W(-1)+O_{G,k}(\lambda),\notag\\
 \frac{\dd}{\dd\zeta}\widetilde W(z(\zeta))
 &=\frac{\lambda}{4R}\Gamma'(\zeta)a_*+
                            O_{G,k}(\lambda e^{-x}).\label{eq:deriv}
\end{align}

Differentiating $N(X)=X^cX$ gives $(\log N(X))'/2=\Scpart(X^{-1}X')$ for any invertible stem $X$. By \eqref{eq:deriv}, $\widetilde W(z(\zeta))^{-1} =W(-1)^{-1}+O_{G,k}(\lambda)$, and by \eqref{eq:gauss}, $\|\Gamma'(\zeta)\|=O(v)$. Applying the identity to $X=\widetilde W(z(\zeta))$ gives
\begin{equation}\label{eq:trace}
 \frac{\dd}{\dd\zeta}\widetilde L(z(\zeta))
 =\frac{\lambda}{4R}
   \Scpart\bigl(W(-1)^{-1}\Gamma'(\zeta)a_*\bigr)
       +O_{G,k}(\lambda^2 v+\lambda e^{-x}) .
\end{equation}
On each straight segment $g'=sv$ with $s=\pm1$. We show that after trimming the segments the scalar part in \eqref{eq:trace} has modulus at least $\eta v/2$, where $\eta$ is given by \eqref{eq:tilt}. Remove a length $K$ in the $x$-coordinate from both ends of each segment. Then
\[
 \|\Gamma'(\zeta)-sv\|
 \le \frac{2ve^{\pi^2/4}}{\sqrt\pi}
                  \int_{|t|>K}e^{-t^2}\,\dd t .
\]
Indeed, $g'(x+t)=sv$ for $|t|\le K$, and elsewhere the difference from $sv$ has modulus at most $2v$. The Gaussian tail tends to zero as $K\to\infty$, so we can choose $K$ to obtain the required lower bound on the scalar part. This $K$ depends only on $G$ and $a_*$. Now choose $\lambda_1\le\lambda_0$ so small that for $\lambda\le\lambda_1$ the inverse of $\widetilde W(z(\zeta))$ is controlled as above and the $O_{G,k}(\lambda^2v)$ error in \eqref{eq:trace} is absorbed. Fix such a $\lambda$. Since $e^{-1/(2v)}=o(v)$ as $m\to\infty$, for all sufficiently large $m$ we have
\[
 \left|\frac{\dd}{\dd\zeta}\widetilde L(z(\zeta))\right|
       \ge c_{G,k}\lambda v .
\]
Let $U$ be the union of the trimmed rectangles. Each of the $m^2$ straight segments originally has length $1/(4v)$ in the $x$-coordinate. We remove $2K$ per segment and at most two additional units at the last endpoint. For large $m$ the total remaining length is at least $m^2/(8v)$. Each rectangle has height two, so $|U|\ge m^2/(4v)$.

In the Dirichlet integral the Jacobian $|z'(\zeta)|^2$ combines with $|\widetilde L'(z(\zeta))|^2$ to give the squared derivative of the composition. Since \eqref{eq:sub} is injective on $U$,
\begin{align*}
 \mathcal D(\widetilde L)
 &\ge\frac1\pi\int_{z(U)}|\widetilde L'(z)|^2\,\dd A(z)
   =\frac1\pi\int_U|(\widetilde L\circ z)'(\zeta)|^2\,\dd A(\zeta)\\
 &\ge c'_{G,k}\lambda^2 v^2\frac{m^2}{v}
   =c'_{G,k}\lambda^2\,\frac{\delta m}{10}.
\end{align*}
Since $\lambda$ is fixed, the right-hand side tends to infinity with $m$.
\end{proof}

\subsection{The limit map}\label{sec:limit} We now iterate the construction and complete the proof.

\begin{proof}[Proof of Theorem~\ref{th:scalar}]
We apply Lemmas~\ref{lem:preserve} and~\ref{lem:energy} repeatedly, starting from $G_0$. Two sequences control the limit. The integers $k_j$ record how many coefficients must be kept to retain a large partial sum in \eqref{eq:dirichlet}, and the numbers $\mu_j$ bound all later perturbations so that distinct points have distinct images in the limit.

\medskip\noindent \emph{Construction of the sequence.} Fix a small $\epsilon>0$ depending only on $G_0$, to be specified at the end of the proof, and set $k_0=1$. At step $j\ge1$ choose
\[
 \epsilon_j=2^{-j-3}\min\{1,\epsilon,\mu_1,\ldots,\mu_{j-1}\},
\]
where the $\mu_i$ are defined at the end of their respective steps and the list is empty at step one. Apply Lemma~\ref{lem:preserve} to the admissible map $G_{j-1}$ with $\epsilon=\epsilon_j$ and $k=k_{j-1}$, and take $\lambda_1$ from Lemma~\ref{lem:energy}. Fix $0<\lambda\le\lambda_1$ and then choose $m$ so large that the map $G_j=(G_{j-1})_{\lambda,m}$ satisfies $\mathcal D(L_j)>2j$. Here $W_j$ is given by \eqref{eq:ext} for $G_j$ and $L_j=\tfrac12\log N(W_j)$. We can choose $k_j>k_{j-1}$ so that
\[
 \sum_{\nu=1}^{k_j}\nu\,\big|[z^\nu]L_j\big|^2>j .
\]
Finally let $\mu_j$ be the minimum of $|G_j(q)-G_j(q')|$ over the compact set of pairs
\[
 1\le |q|,|q'|\le j+1,\qquad |q-q'|\ge1/(j+1).
\]
It is positive by \eqref{eq:weighted}.

\medskip\noindent \emph{Injectivity and divergence.} By the first bound in \eqref{eq:small}, the series of differences $G_j-G_{j-1}$ converges uniformly on $\mathcal E$. Let $G$ denote the limit of the maps $G_j$. For each pair in the set defining $\mu_j$, the change in its image difference after step $j$ is at most $2\sum_{i>j}\epsilon_i<\mu_j/2$. Every pair of distinct points of $\mathcal E$ belongs to one of these sets, so $G$ is injective on the closed exterior.

Since $G_j(1)=G_0(1)$ at every step, \eqref{eq:ext} gives
\[
 W_j(z)-W_{j-1}(z)=\frac{z(G_j(1/z)-G_{j-1}(1/z))}{(1-z)^2}.
\]
The second bound in \eqref{eq:small} shows that this difference has norm at most $\epsilon_j|1-z|$. Hence the $W_j$ converge uniformly on the closed disk to a stem $W$ satisfying
\begin{equation}\label{eq:limit}
 \|W(z)-W_0(z)\|\le\epsilon|1-z|\qquad (|z|\le1).
\end{equation}
In particular $W(0)=1$ and $W(1)=1/d$. For sufficiently small $\epsilon$, $N(W)$ stays uniformly away from zero since $N(W_0)=W_0^2$ has a positive minimum modulus on the closed disk. Passing to the limit in \eqref{eq:ext} gives $M(z)=(1-z)^2W(z)/z$. Its induced map $G(q^{-1})-G(1)$ is injective and omits zero on the punctured ball. Thus $F=M^{-1}$ induces an $f\in\Scal$ by Lemma~\ref{lem:inverse}.

It remains to check that the large partial sums persist. Since $G_{j+1}-G_j=O(q^{-k_j-1})$ at infinity, we have $W_{j+1}-W_j=O(z^{k_j+2})$ at zero. Since $N$ is a polynomial and $W_{j+1}(0)=W_j(0)=1$, we also have $L_{j+1}-L_j=O(z^{k_j+2})$. Thus the coefficients of $L_j$ through degree $k_j$ are unchanged at all later steps. They agree with those of $L=\tfrac12\log N(W)$ by convergence near zero. It follows that $\mathcal D(L)>j$ for every $j$. Since $L(1)=\log(1/d)$ by continuation along the real interval, \eqref{eq:energylimit} gives $\ScalarSum_n(f)/n\to+\infty$.

\medskip\noindent \emph{Growth at the boundary.} The inverses of $W$ and $W_0$ are uniformly bounded by \eqref{eq:quad} and \eqref{eq:limit}. The identity
\[
 W^{-1}-W_0^{-1}=-W^{-1}(W-W_0)W_0^{-1}
\]
therefore gives $\|W^{-1}-W_0^{-1}\|\le C_d\epsilon|1-z|$. Since $W_0$ is a polynomial with $W_0(1)=1/d$, it follows that $W^{-1}=d+O(|1-z|)$. By \eqref{eq:Wform} and \eqref{eq:stem}, uniformly on $|q|=r$,
\[
 f(q)=d\,\frac{q}{(1-q)^2}+O\big((1-r)^{-1}\big).
\]
The modulus of the first term is at most $dr/(1-r)^2$, with equality at $q=r$. Taking the maximum and multiplying by $(1-r)^2$ proves the growth assertion in \eqref{eq:separation}.

\medskip\noindent \emph{Taylor coefficients.} First consider $F_0=z(1-z)^{-2}W_0^{-1}$. By \eqref{eq:renew},
\[
 F_0(z)=\frac{z}{1-z}\,\frac1{1-p(z)},\qquad
 \frac1{1-p(z)}=\sum_{i\ge0}u_i z^i .
\]
If $r_\nu=[z^\nu]p$, then $u_0=1$ and $u_i=\sum_{\nu=1}^i r_\nu u_{i-\nu}$. The $r_\nu$ are nonnegative and sum to one, so induction gives $0\le u_i\le1$. Moreover $u_1=r_1<1$ because $r_2>0$. The only zero of $1-p$ in the closed disk is $1$, and $p'(1)=W_0(1)=1/d$. It follows that
\[
 \frac1{1-p(z)}-\frac{d}{1-z}
\]
is holomorphic on a neighborhood of the closed disk. Its Taylor coefficients tend to zero, so $u_i\to d<1$. Consequently
\[
 \frac{[z^j]F_0}{j}=\frac1j\sum_{i=0}^{j-1}u_i
\]
is strictly less than one for each $j\ge2$ and tends to $d$. The tail of this sequence is bounded away from one, and so are the finitely many earlier terms. We can therefore bound all the averages by $1-2c_d$ for some $c_d>0$.

Finally,
\[
 F-F_0=\frac{z}{1-z}V,\qquad
 V=\frac{W^{-1}-W_0^{-1}}{1-z},\qquad
 \sup_{\DD}\|V\|\le C_d\epsilon .
\]
By Cauchy's estimate each coefficient of $V$ has norm at most $C_d\epsilon$. The coefficient of $z^j$ in $F-F_0$ is the sum of the first $j$ such coefficients. Hence $|a_j|\le(1-2c_d)j+C_d\epsilon j$ for $j\ge2$. Choosing $C_d\epsilon\le c_d$ at the outset proves \eqref{eq:separation}, since both constants depend only on $G_0$.
\end{proof}

\section*{Declarations}

\textbf{Data and code availability.} The proofs in this article require no external datasets. The main results have been formalized in Lean~4 using Mathlib. The source code and instructions for reproducing the verification are available in the GitHub repository \url{https://github.com/renhu9120/quaternionic-milin-robertson} (version~\href{https://github.com/renhu9120/quaternionic-milin-robertson/tree/v1.0.0}{\texttt{v1.0.0}}).

\textbf{Use of generative AI.} The authors used OpenAI tools, including Codex, to search the literature, check mathematical arguments, and Lean formalization. The authors take full responsibility for the mathematical arguments, the formalization, and the final text.

\appendix
\section{Noninjectivity of the odd transform}\label{app:odd}

In the complex case, equality of two values of $\sqrt{f(z^2)}$ implies equality of the squared arguments. Oddness and the fact that the only zero is at the origin then give injectivity. For quaternions let $g$ have stem $G_{\rm odd}(z)=zP(z^2)$. The identity $G_{\rm odd}(z)^2=F(z^2)$ says that $(g*g)(q)=f(q^2)$, but in general $(g*g)(q)$ differs from $g(q)^2$. We show that the odd transforms of the products in Section~\ref{sec:root} take some values on two distinct spheres.

We use the notation of Section~\ref{sec:root}. Thus $a=\cos\theta$, $b=\sin\theta$, $B=A^{-1}$, $s=1-2az+z^2$ and $E=(1-az)^2+\kappa b^2z^2$.

\begin{proposition}\label{prop:odd}
For the parameters in \eqref{eq:parameters} with $0<\theta\le\pi/4$ and $0<\kappa<1$, the odd transform with stem $zP(z^2)$ is defined throughout $\BB$ and is not injective there.
\end{proposition}
\begin{proof}
Put $t=z^2$. By \eqref{eq:P} and \eqref{eq:quad},
\[
 M(z)=G_{\rm odd}(z)^{-1}=\frac{B(t)+s(t)}{2z\sqrt{E(t)}},\qquad
 N(M(z))=\frac{s(t)}t.
\]
Thus $M$ extends holomorphically across the unit circle, and $N(M)$ has no zeros in the punctured disk. By Lemmas~\ref{lem:spheres} and~\ref{lem:inverse}, it suffices to find a quaternion $p$ and two zeros $z_1,z_2\in\DD\setminus\{0\}$ of $N(M(z)-p)$ with $[z_1]\ne[z_2]$. We first find two zeros on the unit circle and then vary $p$ to move both zeros inside.

Write $z=e^{\iu\omega}$ for real $\omega$ and put
\[
 M(z)=\alpha(\omega)+\iu\beta(\omega),\qquad
 N(M(z))=2(\cos 2\omega-a).
\]
At $\omega_1=\pi/4$ write $\alpha=\alpha(\omega_1)$ and $\beta=\beta(\omega_1)$. Since $N(M)=-2a$ there,
\[
 \alpha\cdot\beta=0,\qquad |\beta|^2-|\alpha|^2=2a .
\]
At $\omega_2=\pi-\omega_1$ the stem has value $-\alpha+\iu\beta$ by oddness and complex conjugation. Thus every $p$ perpendicular to both $\alpha$ and $\beta$ with $|p|^2=2a$ gives the two desired boundary zeros.

We claim that $p$ can be chosen so that $p\cdot\beta'(\omega_1)>0$. Divide $B(t)+s(t)$ by $t$ and write
\[
 M(z)=\mu Q,\qquad \mu=\frac{z}{2\sqrt{E(t)}},\qquad
 Q=\frac2t-(u+v+2a)+t(uv+1).
\]
At $\omega_1$ we have $t=\iu$, so
\[
 Q=-(u+v+2a)+\iu(uv-1),\qquad
 \frac{\dd Q}{\dd\omega}=-2(uv+3).
\]
The three quaternions $u+v+2a$, $uv-1$ and $uv+3$ are linearly independent over $\RR$. Indeed, the last two differ by $4$, and $\Vecpart(uv)=ab(e+e')+b^2 e\times e'$ is not parallel to $\Vecpart(u+v)=b(e+e')$.

Multiplication by the nonzero complex number $\mu$ preserves the real plane spanned by the two components of $Q$. Hence $\alpha$ and $\beta$ span this plane and $\alpha\ne0$. In the derivative $\mu'Q+\mu Q'$, the imaginary component of $\mu'Q$ lies in this plane. On the other hand, $Q'$ lies outside the plane and $\mu^{-2}=4(-2a-\iu(1-\kappa)b^2)$ gives $\Imagpart\mu\ne0$. Thus the imaginary component of $\mu Q'$, namely $(\Imagpart\mu)Q'$, lies outside the plane. We can take $p$ to be the projection of $\beta'(\omega_1)$ onto the perpendicular plane, rescaled to length $\sqrt{2a}$. Put $D=p\cdot\beta'(\omega_1)>0$.

Now allow $\omega$ to be complex and keep $\alpha=\alpha(\omega_1)$ fixed. Consider
\[
 \Phi(\omega,\epsilon)=N\bigl(M(e^{\iu\omega})-p-\epsilon\alpha\bigr).
\]
For real $\omega$, $\Imagpart\Phi(\omega,0)=-2p\cdot\beta(\omega)$. Since $\beta(\pi-\omega)=\beta(\omega)$, the two derivatives $\partial_\omega\Phi(\omega_j,0)$ are $A_1-2\iu D$ and $A_2+2\iu D$ for some real $A_1,A_2$. In particular both zeros are simple. Differentiating in $\epsilon$ gives $-2|\alpha|^2$ at the first zero and $2|\alpha|^2$ at the second. The implicit function theorem gives two branches $\omega_j(\epsilon)$ starting at $\omega_j$, with
\[
 \omega_1'(0)=\frac{2|\alpha|^2}{A_1-2\iu D},\qquad
 \omega_2'(0)=\frac{-2|\alpha|^2}{A_2+2\iu D}.
\]
Both derivatives have positive imaginary part. For small real $\epsilon>0$, each $z_j=e^{\iu\omega_j(\epsilon)}$ therefore has modulus $e^{-\Imagpart\omega_j(\epsilon)}<1$. Their real parts still have opposite signs, so $[z_1]\ne[z_2]$. The map induced by $M$ takes the value $p+\epsilon\alpha$ on both spheres. Thus $g$ is not injective by Lemma~\ref{lem:inverse}.
\end{proof}

\end{document}